\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}
\newcommand{\R}{\mathbb R}
\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\TC}{\mathrm{TC}}
\newcommand{\Km}{\operatorname{Km}}

\title[Real multiplication and K3 products]{Hodge and Tate classes on products of K3 surfaces and abelian varieties with real multiplication}
\hypersetup{pdftitle={Hodge and Tate classes on products of K3 surfaces and abelian varieties with real multiplication},pdfauthor={Santiago Pineda Montoya}}
\begin{document}
\begin{abstract}
Let $A$ be a product of simple complex abelian varieties of dimension at least two whose rational endomorphism fields are totally real of degree equal to their dimension. Let $Y$ be a product of projective K3 surfaces, elliptic curves and CM abelian varieties. We show that rational Hodge surjectivity for $A\times Y$ is equivalent to that for $Y$. The corresponding equivalence for rational Tate classes over all finite extensions holds over number fields at each coefficient prime. The proof identifies every K3 transcendental summand which shares a simple Lie ideal with the abelian factors. Such a summand has rank four and is related by algebraic correspondences to the second cohomology of a specified abelian surface. For one arbitrary projective K3 surface the abelian part can also contain non-CM elliptic factors. Using simultaneous mirror monodromy we obtain a rational Tate application to arbitrary products of nonzero rational Dwork quintics, their mirrors and one projective K3 surface. Its Hodge analogue uses a period assertion. A separate application reduces mixed products of abelian varieties of dimension at most three to CM classes and the fourfold case.
With the individual simplicity test for the auxiliary surfaces, adjoining the nonzero rational members of the pencil and their mirrors preserves the rational cycle conjecture for every fixed product of K3 surfaces, under the respective monodromy and period assumptions. Only one geometric elliptic isogeny class can arise from the pencil. We also give a graph criterion for independently adjoined non-CM elliptic factors. It reduces the residual cycle question to a smaller K3 product and explicit CM elliptic factors. The equivalence with the fixed K3 product holds for any power of one surface and for at most three arbitrary K3 positions. We reduce the fourth position to one codimension-three class for a pair of isomorphic rank-eight transcendental structures. For powers of a single surface with imaginary quadratic multiplication and CM elliptic factors we give exact determinant tests, and construct the required classes from the algebraic Kuga--Satake tensor when available.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Products of K3 surfaces pose a specific difficulty for the Hodge conjecture. Two transcendental summands can be isomorphic as rational Hodge structures without a given isomorphism preserving their cup products. Buskin's theorem \cite[Theorem~1.1]{Bus} gives algebraic cycles for rational Hodge isometries. To use it for the products considered here one must first explain what kind of isomorphism can occur and arrange an isometry. We do this by changing the auxiliary abelian surface up to isogeny.

\subsection{Cycle maps and conventions}
We write $\CH^j$ for cycles of codimension $j$ modulo rational
equivalence, and a subscript $\Q$ means tensoring with $\Q$.
Cohomology without a coefficient ring is rational Betti cohomology.
Our convention is that $\Q(1)$ has type $(-1,-1)$.
For a smooth projective variety $X$ over $\C$, let $\HC(X)$ denote the assertions, for all $j$, that
\[
 \CH^j(X)_{\Q}\longrightarrow H^{2j}(X,\Q)\cap H^{j,j}(X)
 \quad\text{is onto}.
\]
For a number field $K\subset\C$, $X/K$ smooth projective, and a prime $\ell$, let $\TC_\ell(X)$ mean that for every finite $L/K$ and every $j$,
\[
 \CH^j(X_L)\otimes\Q_\ell\longrightarrow
 H^{2j}_{\mathrm{\acute et}}(X_{\overline K},\Q_\ell(j))^{G_L}
 \quad\text{is onto},\qquad G_L=\operatorname{Gal}(\overline K/L).
\]
For an abelian variety $B$, put
$\End^0(B)=\End(B_{\overline K})\otimes_\Z\Q$ over a number
field and use endomorphisms over $\C$ in the complex case.
Complex multiplication (CM) means that this algebra contains a
commutative semisimple algebra of dimension $2\dim B$ over $\Q$.
For a polarizable Hodge structure $V$, $\Hg(V)$ denotes the
smallest rational algebraic subgroup of $\mathrm{GL}(V)$ containing
the circle which acts by $z^{p-q}$ on $V^{p,q}$ for $|z|=1$.
For a surface $Z$, $\NS(Z)$ is its Néron--Severi group and
$\rho(Z)$ its rank. In a geometric isogeny decomposition we allow repetitions. Call an abelian variety $A$ admissible here if each of its geometric simple factors $A_i$ satisfies
\begin{equation}\label{eq:rm}
 g_i=\dim A_i\ge2,\qquad E_i=\End^0(A_i)\text{ totally real},
 \qquad [E_i:\Q]=g_i .
\end{equation}
The fields may vary. All factors and products below are projective.

\subsection{Main results}
\begin{introtheorem}\label{intro:rm}
Let $A$ be admissible and $Y$ a finite product of K3 surfaces, elliptic curves and CM abelian varieties, with arbitrary multiplicities. Over $\C$ one has
\[
                     \HC(A\times Y)\quad\Longleftrightarrow\quad\HC(Y).
\]
Over a number field one has, for each prime $\ell$,
\[
                     \TC_\ell(A\times Y)\quad\Longleftrightarrow\quad\TC_\ell(Y).
\]
In particular the equivalences apply to each fixed product without assuming the cycle conjectures on all powers of $Y$.
\end{introtheorem}
The proof is in Section~\ref{sec:main}. In the case of a single K3 surface and no other factors in $Y$, both sides of the respective equivalences hold, by the Lefschetz theorem on divisors and the Mumford--Tate theorem recalled below.

For a surface $Z$, let $T(Z)=\NS(Z)_\Q^\perp\subset H^2(Z,\Q)$ with respect to cup product. The next conclusion underlies the transfer.
\begin{introtheorem}\label{intro:overlap}
Let $S$ be a projective complex K3 surface, and $A_i$ as in \eqref{eq:rm}. In the derived Lie algebra of
$\Hg(H^1(A_i)\oplus H^2(S))$, consider the sum of simple ideals mapping nontrivially to the first summand. If this sum acts nontrivially on $T(S)$, then
\[
   g_i=2,\qquad \rho(S)=18,\qquad T(S)\simeq T(A_i)
\]
by rational algebraic correspondences inverse on these groups. Conversely an isomorphism of these two rational Hodge structures for $g_i=2$ forces such a common action.
\end{introtheorem}
See Lemmas~\ref{lem:overlap} and~\ref{lem:isom}. The proof uses only the weight range and $h^{2,0}=1$ on the K3 side to locate the common representation. The algebraicity argument uses the projectivity and the intersection form of the K3 surface.

\begin{introcorollary}\label{intro:cm}
Let $B$ be an abelian variety with each simple geometric factor either CM, of dimension at most three, or of prime dimension with totally real rational endomorphism field. Assume rational Hodge surjectivity for all CM abelian varieties, and use the fourfold theorem of Markman \cite[Corollary~1.6.1]{Mar}. For each $n\ge1$ one has
\[
       \HC(B_{\C}^n),\qquad
       \TC_\ell(B^n)\quad\text{over a number field, for every }\ell.
\]
\end{introcorollary}
Section~\ref{sec:aux} proves the assertion. The CM input is precisely the statement announced in \cite[\S1]{CM}. We isolate it as a hypothesis and give a subcase independent of that announcement. Theorems~\ref{intro:rm} and~\ref{intro:overlap} use neither this hypothesis nor the fourfold result. Section~\ref{sec:dwork} gives the separate geometric hypotheses for the application to quintics.

\begin{introtheorem}[One K3 surface and the Dwork pencil]\label{intro:dwork}
Let $D_t:\sum_{i=1}^5x_i^5=5t\prod_i x_i$ in $\PP^4$, let $W_t$ be the split mirror of \cite[\S2]{Monodromy}, and take a finite set $I\subset\Q\setminus\{0,1\}$. Let $S$ be any projective K3 surface and $P$ any product of non-CM elliptic curves. Put
\[
             Z=S\times P\times\prod_{t\in I}(D_t^{m_t}\times W_t^{n_t})
             \qquad(m_t,n_t\ge0).
\]
Over number fields, assuming the simultaneous monodromy statement of \cite[Theorem~A]{Monodromy}, one has $\TC_\ell(Z)$ for every $\ell$. With the period implication of Section~\ref{sec:rational} from \cite[Theorem~7.3 and \S8.1]{Orbit}, one also has $\HC(Z_\C)$.
\end{introtheorem}
Theorem~\ref{thm:actual} proves this and a variant allowing several K3 surfaces. The appendix supplies the correspondence on the full middle cohomology. No simplicity test on the two auxiliary surfaces is needed for the single K3 assertion.

\begin{introtheorem}[Fixed K3 products]\label{intro:ell}
Under the respective inputs of Theorem~\ref{intro:dwork}, put
$X=\prod_{t\in I}(D_t^{m_t}\times W_t^{n_t})$. Let $Y=S^b$ for a projective K3 surface and $b\ge0$, or let $Y$ be a product of at most three projective K3 surfaces. For a product $P$ of non-CM elliptic curves one has
\[
 \HC(X\times P\times Y)\iff\HC(Y),\qquad
 \TC_\ell(X\times P\times Y)\iff\TC_\ell(Y).
\]
For a single K3 surface both assertions hold with $P$ any product of elliptic curves. For $Y=S^b$ they hold for all $b$ when the transcendental endomorphism field is CM or $\rho(S)\ge17$.
\end{introtheorem}
The proof proceeds through Theorem~\ref{ell:graph}, Proposition~\ref{ell:fields} and Corollaries~\ref{ell:pencil}, \ref{ell:powers} and \ref{ell:three}. Keeping the K3 product fixed is important. The auxiliary elliptic classes may connect distinct transcendental factors. Paths in a graph allow us to recover the relevant Hodge tensors using each available K3 position at most once. The remaining single-surface calculation in Lemma~\ref{ell:singleCM} uses character orthogonality and the Kuga--Satake correspondence. There is also a different arithmetic range. Under the integer specialization theorem of \cite[Theorem~6.6]{BBU}, Corollary~\ref{ell:box} gives the Hodge conclusions on a set of box density one without using the period implication.

\begin{introtheorem}[The fourth position]\label{intro:four}
The fixed-product equivalences in Theorem~\ref{intro:ell}
extend to four arbitrary K3 positions unless two have
isomorphic transcendental Hodge structures of rank eight
whose endomorphism field contains two different imaginary
quadratic subfields. A mark records a surface whose transcendental structure is the
tensor product of the first cohomologies of a non-CM elliptic
curve and a CM elliptic curve, in the graph described in
Theorem~\ref{ell:graph}. Even then, only the two-mark configuration
of Theorem~\ref{mix:fourthm} requires an additional test.
Write $K,L$ for the distinct imaginary quadratic fields,
$KL$ for their compositum and $F_K,F_L$ for elliptic curves
with CM by these fields. Here $\bigwedge_{KL}^2$ is the exterior
square over $KL$, viewed over $\Q$. It suffices to realize one
nonzero map
\[
  \bigl(\bigwedge\nolimits_{KL}^2 T(S)\bigr)(1)
       \longrightarrow H^1(F_K,\Q)\otimes H^1(F_L,\Q)
\]
by a cycle of codimension three on $S^2\times F_K\times F_L$.
\end{introtheorem}
This calculation comes from an exact family of tests for any
power of $S$ with CM elliptic factors, when the endomorphism
field contains an imaginary quadratic field. For transcendental
rank $d$, Theorem~\ref{mix:exact} gives the first test in degree
$d/4$ with two distinct fields and $d/2$ with just one.
Proposition~\ref{mix:cliff} constructs all these cycles from the
specified algebraic Kuga--Satake tensor when available. For
different surfaces with arbitrary multiplicities,
Proposition~\ref{mix:budget} gives a finite sufficient condition
in terms of their embedded fields and the graph. For all powers of a product of different K3 surfaces,
Theorem~\ref{mix:parity} bounds the number of additional
tests for $k>0$ retained elliptic fields by $2k-1$, relative to
the cycle assertion on all pure K3 powers. All these statements
use rational coefficients. The averaging, projections
onto characters and normalized contractions give no integral
surjectivity assertion.

The fourth-position restriction has a different scope when the
elliptic factors all come from the pencil. The exceptional value
$-1$ contributes just one elliptic isogeny class.

\begin{introtheorem}[The pencil with any fixed K3 product]\label{intro:allk3}
Let $I\subset\Q\setminus\{0,1\}$ be finite, let $Y$ be any finite
product of projective K3 surfaces and put
\[
 X=\prod_{t\in I}(D_t^{m_t}\times W_t^{n_t}),\qquad m_t,n_t\ge0 .
\]
For each $t\ne-1$ with $m_t>0$, use the individual geometric simplicity
assertion of \cite[Proposition~3.15]{Series03} for both auxiliary
surfaces, and at $-1$ use \cite[Lemma~3.14]{Series03} if $m_{-1}>0$.
Assume the simultaneous arithmetic monodromy assertion of
\cite[Theorem~A]{Monodromy} at the coefficient prime. Over number fields,
\[
              \TC_\ell(X\times Y)\quad\Longleftrightarrow\quad\TC_\ell(Y).
\]
Over $\C$, using that monodromy assertion at two and the period
implication in Section~\ref{sec:rational}, one has
\[
              \HC(X\times Y)\quad\Longleftrightarrow\quad\HC(Y).
\]
\end{introtheorem}
See \hyperref[ell:oneclass]{Corollary~\ref*{ell:oneclass}} for the proof,
the variant with further elliptic factors and a consequence for K3
products of mixed ranks. Corollary~\ref{ell:boxesplus} treats a separate
specialization range with different inputs. Neither equivalence
presupposes the cycle conjecture for all powers of $Y$.

\subsection*{Related results}
Appendix~\ref{sec:app} includes the rational retraction of
\cite[\S3]{Series03} in the form needed here. The integral cylinder
of a single family is treated in \cite[Theorems~A and B, Corollary~C]{Series01}.
The generalized Hodge result of \cite[Corollaries~9.7 and E]{Series11}
for K3 products supplies ordinary Hodge classes in a further range.
Its rank-six hypothesis includes $\End_{\rm HS}T=\Q$ and rational
Witt index two. The remaining rank-eight test of
Theorem~\ref{intro:four} concerns a different representation, with
two distinct imaginary quadratic subfields.

\section{Proof strategy and dependencies}
We use the connected rational algebraic group generated by the Hodge circle and denote it by $\Hg$. It is reductive on a direct sum of polarizable pure Hodge structures. Indeed each weight summand is a completely reducible representation of this group by polarizability and the characterization of substructures by invariance under the circle. On a direct summand the image is the corresponding Hodge group by minimality. We use ordinary rational Betti cohomology unless an \'etale realization is specified.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=50mm,y=18mm]
\node[inside] (a) at (0,0) {Real multiplication\\Lemma~\ref{lem:rm}};
\node[inside] (b) at (1,0) {Circle weights\\Lemma~\ref{lem:overlap}};
\node[outside] (c) at (2,0) {Buskin \cite{Bus}\\Hodge isometries};
\node[inside] (d) at (1,-1) {Kummer realization\\Lemma~\ref{lem:isom}};
\node[result] (e) at (2,-1) {Theorem~\ref{intro:overlap}\\common action};
\node[outside] (f) at (0,-2) {Faltings, Commelin\\\cite{GP,Com}};
\node[inside] (g) at (1,-2) {Cycle transfer\\Section~\ref{sec:main}};
\node[result] (h) at (2,-2) {Theorem~\ref{intro:rm}\\equivalences};
\node[assume] (i) at (0,-3) {CM classes \cite{CM}\\fourfolds \cite{Mar}};
\node[inside] (j) at (1,-3) {Determinant tensors\\Section~\ref{sec:aux}};
\node[result] (k) at (2,-3) {Corollary~\ref{intro:cm}\\abelian factors};
\foreach \s/\t in {a/b,b/d,c/d,d/e,e/g,f/g,g/h,i/j,j/k,f/j} \draw[arr] (\s)--(\t);
\draw[arr] (a.south) -- (g.north west);
\end{tikzpicture}
\caption{The two applications use the classical invariant theorems \cite{KP}. The classification in \cite{MZ} enters the last row.}\figlegend
\end{figure}
The K3 equivalence does not use a Hodge conjecture for all products of K3 surfaces. It takes as input only the assertion for the stated auxiliary product. A K3 summand with common action will be removed by a correspondence, while every other K3 summand will be left untouched.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=50mm,y=19mm]
\node[inside] (a) at (0,0) {Splitting\\\ref{orig:mirror}, \ref{prop:ret}};
\node[assume] (b) at (1,0) {Mirror group\\\S\ref{sec:rational}};
\node[assume] (c) at (2,0) {Surface types\\\cite[\S3]{Series03}};
\node[inside] (d) at (0,-1) {Graph theorem\\\ref{ell:graph}};
\node[inside] (e) at (1,-1) {Pencil criterion\\\ref{ell:pencil}};
\node[inside] (f) at (2,-1) {At most one root\\in the pencil};
\node[outside] (g) at (0,-2) {K3 products\\\cite[Cor.~E]{Series11}};
\node[result] (h) at (1,-2) {Mixed ranks\\\ref{ell:oneclass}};
\node[result] (i) at (2,-2) {Theorem~\ref{intro:allk3}\\\ref{ell:oneclass}};
\foreach \s/\t in {a/e,b/e,d/e,c/f,e/i,f/i,e/h,g/h} \draw[arr] (\s)--(\t);
\end{tikzpicture}
\caption{The surface types enter only the right branch. The lower
left input is used to establish surjectivity on particular K3 products.
The arithmetic branch also uses the comparison in Section~\ref{sec:main}.}\figlegend
\end{figure}

\section{The action on a K3 surface}
\begin{lem}\label{lem:rm}
Choose pairwise nonisogenous $A_i$ as in \eqref{eq:rm}, and put $U_i=H^1(A_i,\Q)$. Then
\[
       \Hg\left(\bigoplus_i U_i\right)
           =\prod_i\Res_{E_i/\Q}\SL_2
\]
in the indicated standard representations. The Hodge classes on every product of their powers are generated by divisor classes. For a number-field model the Mumford--Tate conjecture holds at every prime.
\end{lem}
\begin{proof}\label{proof:loc1}
A polarization gives an alternating form $\psi_i$. The Rosati involution fixes $E_i$ pointwise. In fact a nontrivial order-two permutation of the real components of $E_i\otimes\R$ contradicts positivity of the trace form on their difference. The trace pairing defines a nondegenerate $E_i$-alternating form $\Psi_i$ by
\[
    \operatorname{Tr}_{E_i/\Q}(a\Psi_i(x,y))=\psi_i(ax,y)
                         \qquad (a\in E_i).
\]
Self-adjointness and uniqueness imply bilinearity over $E_i$ and alternation. The $E_i$-dimension is two, so the symplectic centralizer is $\Res_{E_i/\Q}\SL_2$. Over $\C$ write $U_i=\bigoplus_\sigma U_{i,\sigma}$ after extending scalars, one plane per embedding. Each plane comes from a real plane and has one line of each Hodge type.

The rational commutant of the Hodge group on the sum is $\prod_i E_i$. Indeed a rational Hodge map on first cohomology, dualized and multiplied by an integer, preserves integral homology and defines a complex torus homomorphism. It is algebraic by projectivity. Conversely each geometric homomorphism respects Hodge structures. Commutation with a connected group can be tested by linear equations for its Lie algebra, so the commutant extends by scalars. Thus the planes are irreducible and mutually nonisomorphic by complete reducibility. A reductive Lie subalgebra of $\mathfrak{sl}_2$ acting irreducibly on the plane is all of it, since every proper subalgebra is solvable and has an invariant line. Each target ideal therefore receives exactly one simple ideal, because images of distinct source ideals commute and each is an ideal. A source shared by two target ideals identifies the two standard modules, every automorphism of $\mathfrak{sl}_2$ being inner. This contradicts the commutant calculation. Equality of connected groups follows.

On powers, project from tensor powers to the exterior powers giving cohomology. The projections split by antisymmetrization over $\Q$. In each standard plane, tensor invariants are spanned by the alternating pairing on matched slots \cite[\S10.3]{KP}. Consequently all invariants on the exterior algebra are generated by classes in degree two. This spanning assertion descends from $\C$ by equality of dimensions, and the rational degree-two classes are algebraic by the Lefschetz $(1,1)$ theorem.

Over a number field pass to a finite extension defining all endomorphisms and making the algebraic image connected. Faltings's semisimplicity and homomorphism theorem in the form of \cite[Theorem~2.3]{GP} gives the same commutant on $\ell$-adic cohomology. The preceding argument inside the common-similitude group gives the entire product of special linear groups in the derived group. More explicitly, the center acts by scalars on each plane, so removing the center leaves each plane irreducible. Any identification of two planes for the derived group also commutes with the connected center, since their two scalar characters have the same square by the common multiplier. The center cannot have distinct such characters on a connected torus. Hence there are no identifications. The multiplier has infinite image by the cyclotomic character, so the group is the full common-similitude group, which is also the Mumford--Tate group by the Hodge calculation and homotheties.
\end{proof}

Let $S$ be a K3 surface, and let $\mathfrak d$ be the derived Lie algebra of the joint Hodge group of $U_i$ and $H^2(S)$. The joint projection supplies a rational ideal $\mathfrak s_i$ mapping isomorphically to $\Lie\Hg(U_i)$. Indeed, for the surjection of semisimple Lie algebras take the centralizer of its kernel. This construction works unchanged if other factors are included. The ideal maps onto the corresponding ideal of a smaller list containing $U_i$ and injectively to it, by the isomorphism on $U_i$.

\begin{lem}\label{lem:overlap}
If $\mathfrak s_i$ acts nontrivially on $H^2(S)$, then $g_i=2$ and
\[
 T(S)_{\C}\simeq U_{i,\sigma}\otimes U_{i,\tau}
                       \simeq T(A_i)_{\C},\qquad \sigma\ne\tau .
\]
The two transcendental structures are isomorphic over $\Q$ as Hodge structures. Their endomorphism rings in rational Hodge structures are $\Q$.
\end{lem}
\begin{proof}\label{proof:loc2}
The real simple summands of $\mathfrak s_i$ are split copies of $\mathfrak{sl}_2(\R)$. Write the complex irreducibles as
\[
    L_{\boldsymbol a}=\bigotimes_{\sigma}
              \operatorname{Sym}^{a_\sigma} U_{i,\sigma},
     \qquad a_\sigma\ge0,\qquad n=\sum_\sigma a_\sigma .
\]
They have real forms given by the same expression. On an isotypic summand $L_{\boldsymbol a}\otimes M_{\boldsymbol a}$ of $H^2(S)_{\C}$, the Hodge circle acts by its indicated action on the first factor and an action on the multiplicity space. For this, identify $M_{\boldsymbol a}$ with $\Hom_{\mathfrak s_i}(L_{\boldsymbol a},H^2(S)_\C)$, using conjugation by the circle on each side. The circle normalizes the ideal, and its conjugation there is the one on $U_i$ since projection is an isomorphism. The multiplicity space has a real form and its integer weights for the circle occur in opposite pairs. With the convention $z^{p-q}$, the weights on $L_{\boldsymbol a}$ range from $-n$ to $n$ in steps of two. For every multiplicity weight $d$,
\[
                \{d-n,d-n+2,\ldots,d+n\}\subset\{-2,0,2\}.
\]
Thus $n\le2$. If $n=1$ the weights on the multiplicity space are $1,-1$, both present. If $n=2$ they are zero. In either nontrivial case the isotypic summand contributes at least one dimension of type $(2,0)$.

There can be only one nontrivial isotypic summand, since $h^{2,0}(S)=1$. Its tuple must be fixed by the action of $\operatorname{Gal}(\overline\Q/\Q)$ on the embeddings. Indeed the representation of $\mathfrak s_i$ is rational, and the irreducibles just described and their multiplicities can be computed over $\overline\Q$ before passing to $\C$. Transitivity forces every $a_\sigma$ to be equal. From $g_i\ge2$ we get $g_i=2$, both entries equal to one and multiplicity exactly one. The remaining summands are of type $(1,1)$, because the single nontrivial summand contains both extreme lines. The rational fixed space of the ideal is therefore algebraic by Lefschetz, and conversely every rational divisor is fixed. The nontrivial summand is its orthogonal complement by invariance of the form.

On $A_i$ the decomposition of $\bigwedge^2 U_i$ gives the same four-dimensional representation and two trivial lines, one for each $\bigwedge^2 U_{i,\sigma}$. The commutant of the nontrivial summand consists of scalars. All other ideals and the center of the joint Hodge Lie algebra act there by scalars commuting with $\mathfrak s_i$. Such scalars vanish since the Lie action preserves the nondegenerate cup product. The one-dimensional space of intertwiners between the two copies is thus a space of Hodge maps. Linear equations over $\Q$ give a nonzero rational map, necessarily an isomorphism. The endomorphism assertion follows by the same scalar calculation.
\end{proof}

\section{Making the comparison algebraic}
A rational Hodge similarity between transcendental spaces need not give a rational isometry by rescaling the map. We realize the rescaled quadratic space on another Kummer surface before applying \cite{Bus}. We write $U$ for the rational hyperbolic plane and denote multiplication of a form by $c$ through $q\mapsto cq$, reserving parentheses on cohomology for Tate twists.

\begin{lem}\label{lem:isom}
Let $A$ be an abelian surface satisfying \eqref{eq:rm} and $S$ a projective K3 surface with a rational Hodge isomorphism $f:T(S)\to T(A)$. Then $f$ and $f^{-1}$ are induced on these spaces by rational algebraic correspondences.
\end{lem}
\begin{proof}\label{proof:loc3}
By Lemma~\ref{lem:rm} and the exterior-square decomposition in Lemma~\ref{lem:overlap}, $\End_{\rm HS}T(A)=\Q$. The two nondegenerate forms differ by a scalar:
\[
          q_S(x,y)=c\,q_A(fx,fy),\qquad c\in\Q_{>0}.
\]
Indeed the endomorphism defined by their comparison is Hodge, and the real plane of the extreme Hodge types is positive for both forms. Since $H^2(A,\Q)$ is $U^3$ by the exterior algebra on $H^1(A)$, we obtain a rational isometric embedding
\[
       (T(S),q_S/2)\hookrightarrow (H^2(A,\Q),cq_A/2)
                   \simeq U^3 .
\]
The last isometry rescales one vector in each hyperbolic pair. Its image $T'$ has signature $(2,2)$ and the complement has signature $(1,1)$.

We recall the geometric realization explicitly, cf.\ \cite[Chs.~1, 3 and 14]{Huy}. Identify $U^3$ with $\bigwedge^2 L$ for $L=\Q^4$ with a volume generator, using exterior product. The transported period line has a generator $\omega$ with $\omega\wedge\omega=0$ and $\omega\wedge\overline\omega>0$ in this orientation. The first equation gives $\omega=u\wedge v$ since a nonzero alternating matrix of size four with zero Pfaffian has rank two. The second implies $P=\langle u,v\rangle$ and $\bar P$ are complementary. Set $L^{1,0}=P$, $L^{0,1}=\bar P$ and choose the standard lattice in $L$. Its dual lattice and the dual complex structure define a two-dimensional complex torus $B$ with $H^1(B,\Q)=L$. The orientation agrees with the chosen one by the positivity above. Its $(1,1)$ part is the orthogonal complement of the two extreme lines. Thus $(T')^\perp$ consists of $(1,1)$ classes. This rational plane contains a rational vector of positive square by density. Clearing denominators gives a real integral $(1,1)$ form whose Hermitian matrix has positive determinant. In complex dimension two it is definite. A change of sign gives a polarization by the Riemann bilinear relations, so $B$ is projective. Since $T(S)$ has no nonzero rational $(1,1)$ class, $T(B)=T'$.

Blow up $B$ at its sixteen points of order two, with maps $p:\widetilde B\to B$ and $q:\widetilde B\to\Km B$ to the smooth Kummer K3 surface. The map $q_*p^*$ multiplies the form on $H^2(B)$ by two, since
\[
      q^*q_*p^*= (1+[-1]^*)p^*=2p^*
\]
where the involution is lifted to the blow-up. The sixteen exceptional curves contribute sixteen independent algebraic classes orthogonal to the image. Dimension $6+16=22$ and the projection formula give $T(\Km B)=q_*p^*T(B)$, with inverse $p_*q^*/2$. Hence we have a rational Hodge isometry from $T(S)$ to $T(\Km B)$. The full rational K3 forms are isometric, both coming from the K3 lattice $U^3\oplus E_8(-1)^2$ after rationalization. Witt's extension theorem for quadratic spaces extends the isometry to $H^2$, and the complementary spaces are of type $(1,1)$, so the extension is Hodge. Buskin's theorem \cite[Theorem~1.1]{Bus} applies to the two projective K3 surfaces, also to the inverse. Composition gives algebraic inverse Hodge maps between $T(S)$ and $T(B)$.

We verify that $B$ is isogenous to $A$. For the joint Hodge group on $H^1(A)\oplus H^1(B)$ the Lie kernel on $H^1(A)$ acts trivially on $T(B)$ by the Hodge isomorphism $T(B)\simeq T(A)$ and on $\NS(B)_\Q$ by definition. It is zero on $H^1(B)$, as the derivative of the exterior square in dimension four is injective. In a basis the vanishing of $(Xe_j)\wedge e_k+e_j\wedge Xe_k$ for all $j\ne k$ first kills every off-diagonal entry and then gives $X_{jj}+X_{kk}=0$ for each pair. The joint Lie algebra is therefore $\Lie\Hg(H^1(A))$. Over $\C$ both simple ideals act nontrivially on $H^1(B)$ because they do on $T(B)$. Each irreducible of highest weights $(a,b)$ has circle weights with extremes $\pm(a+b)$. Here the Lie algebra has zero center and the circle projects to the standard circles on $A$, so only $(1,0)$ and $(0,1)$ are possible on $H^1(B)$. Each occurs once by dimension. Hence the two first cohomologies are isomorphic over $\C$ as joint modules. By solving the intertwining equations over $\Q$ and using that the nonvanishing determinant defines a nonempty Zariski open in the solution space, they are isomorphic as rational Hodge structures. This gives an isogeny by the torus argument of Lemma~\ref{lem:rm}. Isogeny pullback and normalized pushforward identify the transcendental groups algebraically. Their composite with the preceding maps agrees with $f$ up to a rational scalar by the scalar endomorphism assertion. Rescaling finishes the proof.
\end{proof}

An isomorphism $T(S)\simeq T(A_i)$ for a surface as above intertwines the joint action, which is nontrivial on $T(A_i)$. Thus it forces the common action in Theorem~\ref{intro:overlap}. The two lemmas prove that theorem.

\section{Transfer to a fixed auxiliary product}\label{sec:main}
\begin{proof}[Proof of Theorem~\ref{intro:rm}]\label{proof:loc4}
First work over $\C$. Replace $A$ up to isogeny by a product of powers of the pairwise nonisogenous $A_i$. Isogeny pullback is an isomorphism on rational cohomology with algebraic inverse, by the projection formula. In the joint Hodge group of $H^1(A)$ and the indicated generators of the cohomology of $Y$, take the ideals $\mathfrak s_i$ as above. None acts on a CM factor, whose group is commutative. None acts on the generating first cohomology of a non-CM elliptic factor either. Indeed a nonzero action would inject the rational simple Lie algebra $\Res_{E_i/\Q}\mathfrak{sl}_2$ of dimension $3g_i\ge6$ into $\mathfrak{sl}_2$. Rational simplicity follows by transitivity on the absolutely simple summands.

Let $Y_0$ be the product left after discarding every K3 factor where at least one $\mathfrak s_i$ acts nontrivially. On the joint sum for $A$ and $Y_0$ these ideals give the full Lie algebra of $\Hg(H^1(A))$ acting on $A$ alone. Hence in every multidegree the rational Hodge classes on $A\times Y_0$ are spanned by exterior products of Hodge classes on each side. To see this, take invariants for those ideals first. Their invariant space on $A$ is fixed by the Hodge circle, and vanishes in odd degree by $-1$ in each standard representation. Coefficients in a rational basis are then Hodge classes on $Y_0$. This reasoning allows arbitrary additional powers of the $A_i$, since their representations are repeated copies.

A discarded K3 surface contributes only Tate lines and a copy of $T(A_i)$ via Lemma~\ref{lem:isom}. The requisite rational projectors are algebraic. On either surface the degree-zero and top projectors use a point, and the divisor projector uses a rational divisor basis and the inverse of its intersection matrix. On an abelian surface first project to degree two by polynomial interpolation in $[2]^*$, with distinct eigenvalues $2^j$ in degrees $j=0,\ldots,4$. Concretely, if $\{D_a\}$ is the divisor basis, write $G_{ab}=\int D_aD_b$.
For an abelian surface $B$ the two correspondences act as
\[
 \pi_2=\prod_{\substack{0\le i\le4\\i\ne2}}
           \frac{[2]^*-2^i\mathrm{id}}{4-2^i},
 \qquad
 \pi_{\rm div}=\sum_{a,b}(G^{-1})_{ab}\,D_a\times D_b .
\]
The first expression denotes composition of rational correspondences,
with $[2]^*$ represented by the transpose graph of multiplication
by two. The Hodge index theorem makes $G$ invertible.
The second map takes $D_c$ to
$\sum_{a,b}G_{ca}(G^{-1})_{ab}D_b=D_c$ and kills the orthogonal
complement and every degree other than two. Thus
$\pi_2-\pi_{\rm div}$ is the required projector on cohomology. Thus every Hodge class on $A\times Y$ is the image by algebraic correspondences of a sum of Hodge classes on products of $Y_0$ with powers of the $A_i$, allowing Tate twists. The classes on the abelian side are algebraic by Lemma~\ref{lem:rm}. The assertion $\HC(Y)$ implies $\HC(Y_0)$ by pullback and restriction at points of the other factors. This proves sufficiency. Restricting at a point of $A$ gives necessity.

For the arithmetic statement, Commelin's theorem \cite[Theorem~10.3 and Remark~10.4]{Com} applies to the joint collection. Projective K3 surfaces give abelian motives satisfying the Mumford--Tate conjecture in the sense used there. The other factors satisfy it by Lemma~\ref{lem:rm}, the elliptic case of the same argument for non-CM curves, and the CM theorem of Pohlmann \cite[\S1]{Yu}. One may pass to a finite extension to realize the decompositions, since the connected algebraic image is unchanged. Consequently, for both $X=Y$ and $X=A\times Y$, comparison identifies the union of invariants over finite extensions in degree $2j$ twisted by $j$ with the scalar extension to $\Q_\ell$ of the rational Hodge classes. Indeed this union is the fixed space of the identity component of algebraic monodromy. One inclusion follows because an open subgroup has the same connected closure and the other by passing to the kernel of the finite component action.

For clarity, under this comparison $\HC(X_\C)$ is equivalent to $\TC_\ell(X)$. A complex cycle on a variety defined over $\overline K$ gives the same rational cohomology class as a cycle over $\overline K$. Spread each subvariety to a flat family on a smooth connected parameter scheme over $\overline K$ and take a closed point there. On the constant projective variety the cycle class of a fibre is locally constant, by compatibility of refined pullback and comparison, and the complex base is connected. The resulting finite set of cycles descends to a number field. For a class $\alpha$ fixed by $G_L$, choose a common finite
Galois extension $L'/L$ defining its representing combination $z$,
and put $f:X_{L'}\to X_L$. On geometric cohomology,
\[
 \operatorname{cl}_\ell\!\left(\frac{f_*z}{[L':L]}\right)
 =\frac{1}{[L':L]}
    \sum_{\sigma\in\operatorname{Gal}(L'/L)}\sigma\alpha
 =\alpha .
\]
The equality follows by base change to $\overline K$, where the
finite projection is the disjoint union indexed by the embeddings
of $L'$ over $L$. Division here uses rational coefficients.
In particular the argument gives no integral descent when
$\ell$ divides $[L':L]$. Conversely if every potential invariant is algebraic over some finite extension with $\Q_\ell$ coefficients, the quotient of the rational Hodge space by the rational cycle span vanishes after the faithful scalar extension to $\Q_\ell$. This proves the equivalence for each $X$ and proves Theorem~\ref{intro:rm}.
\end{proof}

\section{A separate reduction to CM classes}\label{sec:aux}
We next allow simple abelian factors with a different Hodge group. The argument below concerns the abelian product and makes no independence assertion between its unitary factors and an additional K3 surface.

\begin{proof}[Proof of Corollary~\ref{intro:cm}]\label{proof:loc5}
Work up to geometric isogeny. Combine all CM factors into one product $C$, and write $B_i$ for representatives of the remaining simple isogeny classes. By the classification of Moonen--Zarhin and the theorem of Tankeev quoted there \cite[\S\S2.1--2.4 and Theorem~2.7]{MZ}, the following are all the possibilities for the derived Lie action on $H^1(B_i)_\C$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In type I the complex group is a product of symplectic groups, each acting on its own standard space. This includes the case of a single symplectic factor. The Rosati form gives an alternating form over the totally real endomorphism field by the trace argument above.
\item For a quaternionic surface the derived complex group is $\SL_2$ acting on two copies of the standard plane.
\item For a simple non-CM threefold with imaginary quadratic endomorphism field $F$ the Hodge group is unitary of signature $(2,1)$, with derived complex group $\SL_3$ acting on $V\oplus V^\vee$.
\end{enumerate}
Every indicated irreducible constituent has both Hodge types of weight one. This follows from the real symplectic structure on the real-embedding spaces in (i), the nontrivial circle on the two equivalent standard copies in (ii), and the signature in (iii). In (ii) one can choose either standard copy as a submodule for the full group, which is semisimple.

No simple ideal can be shared by two different $B_i$. Otherwise a pair of irreducible constituents would be equivalent for the joint derived Lie algebra. For the symplectic Lie algebras all automorphisms are inner, and for $\mathfrak{sl}_3$ both dual choices occur. The one-dimensional space of intertwiners between the selected constituents is stable under the Hodge circle by normality. A nonzero element is invertible, and its circle weight must be zero, since a shift preserving the two extreme weights $\{-1,1\}$ is zero. To pass from a complex intertwiner to a rational Hodge map we must check the whole space, since a complex circle-fixed line need not be defined over $\Q$. The space
\[
 \Hom_{\mathfrak h^{\rm der}}\bigl(H^1(B_i)_\C,H^1(B_j)_\C\bigr),
 \qquad \mathfrak h=\Lie\Hg\bigl(H^1(B)\bigr),
\]
is spanned by the intertwiners just considered, grouped by equivalent irreducible constituents of the full representations restricted to the derived Lie algebra. All these intertwiners have weight zero by the same argument. The derived Lie algebra is rational, so the space is defined over $\Q$ by linear equations, so it contains a nonzero rational map fixed by the Hodge circle, contradicting nonisogeny. Thus the derived Lie action is the product of the indicated actions. No assertion about independence of the central tori is needed.

In a tensor word of first cohomologies, take invariants for this derived Lie algebra. For (i) and (ii) the invariant theorem for symplectic groups gives products of pair tensors, all of Hodge type $(1,1)$, hence generated over $\Q$ by divisor components. For (iii) the invariant theorem for $\SL_3$ \cite[\S8.4]{KP} gives evaluations and determinant tensors on triples of copies of $V$ or of $V^\vee$. The evaluators are invariant under the full unitary group. The two determinant lines descend together to a rational two-dimensional subspace
\[
      D_i\subset\bigwedge^3 H^1(B_i)=H^3(B_i),\qquad
      (D_i)_\C=\bigwedge^3 V\oplus\bigwedge^3 V^\vee.
\]
Indeed the two spaces in the sum are obtained from the two embeddings of $F$ acting on $H^1$, and field conjugation exchanges them. Their Hodge types are $(2,1)$ and $(1,2)$. Thus $D_i(1)$ is a polarized rational Hodge structure of weight one and dimension two with imaginary quadratic multiplication. It is $H^1(E_i')$ for a CM elliptic curve $E_i'$, by choosing a lattice and clearing the denominators of the polarization. The isomorphism $H^1(E_i')\to D_i(1)$ corresponds via duality to a rational class of type $(2,2)$ in
\[
                 H^1(E_i')\otimes H^3(B_i)\subset H^4(E_i'\times B_i).
\]
The fourfold theorem \cite[Corollary~1.6.1]{Mar} makes this class algebraic. To place the image in three separate tensor slots, pull back by addition $B_i^3\to B_i$ and project to multidegree $(1,1,1)$ by polynomials in multiplication by two. On decomposable exterior tensors the map is the alternating sum of all permutations, so it realizes precisely the required determinant spaces.

For each choice of pairs and triples we have now obtained a rational Hodge map, induced by correspondences, from a tensor word in $H^1(C)$ and $H^1(E_i')$ with Tate twists to the given word. Use rational bases of the pair spaces and both determinant lines together as $D_i$. The direct sum of these maps surjects onto the derived invariants: this follows after extension to $\C$ from the multilinear invariant theorems, hence over $\Q$. All unpaired CM slots are retained. Since polarizable pure Hodge structures of a fixed weight form a semisimple category, every Hodge class in the target lifts to Hodge classes on the source. Apply the CM hypothesis to the entire product of the CM varieties, including the elliptic curves just introduced. This treats possible relations among the centers. Tensor slots are realized by distinct factors and isolated by the spectral projectors in multiplication by two. Passing from tensors to exterior powers by cup product, with rational antisymmetrization as section, proves $\HC(B^n)$.

Over a number field the individual Mumford--Tate statements follow from the CM theorem, the elliptic case, and the prime-dimensional case in \cite[Remark~10.4]{Com}. The product follows by \cite[Theorem~10.5]{Com}. The comparison and descent in Section~\ref{sec:main} prove the Tate assertion.
\end{proof}

If the only simple CM factors present before introducing the $E_i'$ are elliptic, the CM hypothesis can be omitted. For pairwise nonisogenous CM elliptic curves the rational character spaces of their norm-one tori are the distinct imaginary quadratic characters. The joint Hodge torus surjects on each factor. A kernel on rational character spaces would have to contain one of these pairwise nonisomorphic lines, which is impossible by surjectivity. Thus the tori act independently up to isogeny. In each group of repeated copies, invariants match the two opposite characters in pairs and are generated by divisors. The same argument covers the absence of CM factors. The fourfold theorem is needed here only when case (iii) contributes determinant tensors.

\subsection{Products with a non-CM elliptic part}
The following refinement matters when an auxiliary surface splits. Write $U$ for a rational hyperbolic plane with Gram matrix $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Call the following condition on a projective K3 surface $S$ the embedding condition:
\begin{equation}\label{eq:embed}
                 (T(S),q_S/2)\ \lhook\joinrel\longrightarrow\ U^3
                 \quad\text{isometrically over }\Q .
\end{equation}
Its relevance is classical, in particular for Kummer surfaces and their isogenies, cf.\ \cite[Ch.~14]{Huy}. We need only the rational version. If $r=\dim T(S)\le3$ then \eqref{eq:embed} holds. Indeed for any quadratic space $W$ the form $W\oplus(-W)$ is hyperbolic by the diagonal isotropic subspace. For $r=4$ the condition is equivalent to rational isotropy. One direction follows by intersecting the image with a totally isotropic three-space in $U^3$. Conversely split off a hyperbolic plane using an isotropic vector and a dual vector adjusted by a multiple of the former to be isotropic. Embed the two-dimensional remainder into $U^2$ by the same doubling argument.

The geometric construction in Lemma~\ref{lem:isom} works for \eqref{eq:embed} before its final isogeny argument. More precisely, the image has signature $(2,r-2)$ and its complement has signature $(1,5-r)$, so $2\le r\le5$. The positive rational class used there still exists. The period line constructs a projective abelian surface $B$, and the full K3 isometry with $\Km B$ constructed by extending the transcendental isometry gives, by \cite{Bus}, inverse algebraic maps
\[
                        T(S)\ \rightleftarrows\ T(B).
\]
In this use there is no prior abelian surface to which $B$ must be isogenous.

\newpage
\begin{prop}\label{prop:ellK3}
Let $A$ satisfy \eqref{eq:rm} factor by factor, with the empty product allowed. Let $P$ be any product of non-CM elliptic curves. For a single arbitrary projective K3 surface $S$ one has, in their respective settings,
\[
             \HC(A\times P\times S),\qquad
             \TC_\ell(A\times P\times S)\quad\text{for all }\ell .
\]
No CM Hodge hypothesis and no fourfold theorem is needed. Under the CM and fourfold inputs of Corollary~\ref{intro:cm}, any finite product of K3 surfaces satisfying \eqref{eq:embed} can instead be combined with an arbitrary abelian variety as in that corollary.
\end{prop}
\begin{proof}\label{proof:loc6}
For the first statement Theorem~\ref{intro:rm} reduces the question to $P\times S$. Work over $\C$ first. Choose representatives $E_j$ of the isogeny classes in $P$. The argument of Lemma~\ref{lem:rm} with rational endomorphism field gives one split $\mathfrak{sl}_2$ per representative. Lift these ideals to the joint derived Lie algebra with $H^2(S)$ by taking the centralizer of the kernel. If all act trivially on $H^2(S)$, invariants factor as in Section~\ref{sec:main}. The elliptic part is generated by divisors and the K3 part by the fundamental class, divisors and points.

Otherwise let $\mathfrak s$ be one of the acting ideals and $V=H^1(E_j,\Q)$ its standard plane. The rational irreducibles are $\operatorname{Sym}^n V$ since the ideal is split. The weight calculation of Lemma~\ref{lem:overlap} with one embedding leaves just two possibilities for the nontrivial part:
\[
       \operatorname{Sym}^2 V\quad\text{or}\quad V\otimes M,\qquad
       M=\Hom_{\mathfrak s}(V,H^2(S,\Q)),\quad \dim M=2
       \ \text{in the second case}.
\]
Indeed there is just one $(2,0)$ line. For $n=2$ the multiplicity space has circle weight zero and hence dimension one. For $n=1$ its weights $1,-1$ each have multiplicity one. All remaining vectors are of type $(1,1)$, and the fixed space is rational, so the nontrivial part equals $T(S)$. In the second case any invariant symmetric form is an alternating form on $V$ tensored with an alternating form on $M$: this follows from $\dim(\bigwedge^2 V)^{\mathfrak s}=1$ and $(\operatorname{Sym}^2 V)^{\mathfrak s}=0$. Thus $v\otimes M$ for any rational $v\ne0$ is totally isotropic. Both cases satisfy \eqref{eq:embed}.

Use the resulting surface $B$. It cannot be CM since then the Hodge group on $T(B)$ would be commutative, contrary to the nonzero action of the perfect Lie algebra $\mathfrak s$ on $T(S)$. Any CM simple factor of $B$ must therefore be elliptic. The proof of Corollary~\ref{intro:cm} for factors of dimension at most two with only elliptic CM factors gives $\HC(P\times B)$ using just divisor classes. Projecting to $T(B)$ and transferring to $T(S)$ proves the claim, since the remaining summands on $S$ are algebraic.

For the last assertion replace each $S$ satisfying \eqref{eq:embed} by the corresponding $T(B)$ and Tate lines. Apply Corollary~\ref{intro:cm} to the entire resulting abelian product. This step allows simple CM abelian surfaces. In both assertions, comparison for the original factors as in Section~\ref{sec:main} gives the arithmetic result. It is unnecessary to choose number-field models for the new complex surfaces $B$.
\end{proof}

\subsection{A fixed product of K3 surfaces and several elliptic curves}
\label{sec:ellgraph}
We give a criterion which keeps the given multiplicities of the K3
surfaces. The distinction between one elliptic isogeny class and
several comes from a parity condition on tensor indices.

Write $V_E=H^1(E,\Q)$ for an elliptic curve $E$. For non-CM $E$,
say that $E$ occurs in $S$ if the simple ideal mapping onto
$\mathfrak{sl}(V_E)$ in the joint derived Hodge Lie algebra of
$V_E\oplus T(S)$ acts nontrivially on $T(S)$. This depends only
on the isogeny class of $E$. The same test can be made in a larger
joint group. Indeed the projection of derived Lie algebras is
surjective, and in a semisimple Lie algebra the complementary
ideal to its kernel maps isomorphically onto the quotient.

\begin{lem}\label{ell:types}
A non-CM elliptic curve $E$ occurs in $S$ precisely in the
following two cases, stated up to isomorphism of rational Hodge
structures:
\[
 T(S)\simeq\operatorname{Sym}^2 V_E,\qquad
 T(S)\simeq V_E\otimes V_F,\quad F\ \text{elliptic and not isogenous to } E .
\]
These isomorphisms and their inverses are induced on the indicated
summands by algebraic correspondences. The non-CM classes occurring
in $S$ are exactly the non-CM classes in the displayed expression.
In the second case $F$ is unique up to isogeny once $E$ is fixed.
\end{lem}
\begin{proof}\label{proof:loc7}
The calculation in Proposition~\ref{prop:ellK3} gives the two
representations. In the second, the subspace
$M=\Hom_{\mathfrak{sl}(V_E)}(V_E,T(S))$ of the internal Hom is
rational and preserved by the Hodge circle, since the circle
normalizes this ideal. It has weight one, has both types with
multiplicity one and is polarizable as a Hodge substructure.
Choosing a lattice and multiplying the polarization by an integer
gives $M\simeq V_F$ by the Riemann bilinear relations. Evaluation is
a Hodge map. An isogeny $F\sim E$ would give a rational line of
type $(1,1)$ from $\bigwedge^2V_E$, excluded by the definition of
$T(S)$ and the divisor theorem. The Hom description recovers $V_F$
and hence its isogeny class. In the first case the multiplicity
line has weight zero and type $(0,0)$. Conversely the simple ideals
for distinct non-CM elliptic classes act independently, as in
Proposition~\ref{prop:ellK3}, while a CM elliptic curve has
commutative Hodge group. Applying this to the two expressions and
any further non-CM curve proves the assertion about occurrences.

To verify algebraicity, use the non-CM abelian surface $B$ and
the algebraic identification of $T(S)$ with $T(B)$ constructed in
Proposition~\ref{prop:ellK3}. Put $B'=E^2$ or $E\times F$,
respectively. The target in $H^2(B')$ has an algebraic projector.
Use degree-one projectors on each curve and, for $E^2$, apply also
$(1-\tau^*)/2$, where $\tau$ exchanges the factors and acts by
minus the tensor interchange on bidegree $(1,1)$ in the
K\"unneth decomposition. Extend each Hodge map between $T(B)$
and this target by zero using the projectors. Duality gives
classes of type $(2,2)$ on $B\times B'$. All its simple factors
have dimension at most two and every CM factor is elliptic.
The divisor argument following Corollary~\ref{intro:cm}, together
with cases (i) and (ii) of its proof, makes both classes algebraic.
Composition with the correspondences for $S$ proves the claim.
\end{proof}

Let $Y=\prod_{j=1}^m S_j$ be a product of projective K3 surfaces
and $P$ a product of non-CM elliptic curves, either possibly empty.
Construct a finite graph as follows.
\begin{enumerate}[leftmargin=*]
\item Start with one vertex for each isogeny class in $P$, called
a root. Whenever a vertex $E$ occurs in an as yet unused position
$S_j$, use that position and apply Lemma~\ref{ell:types}.
\item For a symmetric square place a loop at $E$. For
$V_E\otimes V_F$ with $F$ non-CM draw an edge from $E$ to $F$,
adding the vertex $F$ if necessary. If $F$ is CM put a mark
labelled by $F$ at $E$, without adding a vertex.
\item Continue until no further position can be used. Write $Y_0$
for the product of the unused positions and $C$ for the product
of the CM curves on the marks, one copy per mark.
\end{enumerate}
Each step uses a new position. Lemma~\ref{ell:types} shows that
the construction selects exactly the positions reachable from
the roots by non-CM occurrences. It is independent of the order.
Repeated factors give separate positions, even for identical marks.

\begin{thm}\label{ell:graph}
For every admissible $A$, including the empty product, one has
\[
 \HC(A\times P\times Y)\quad\Longleftrightarrow\quad\HC(Y_0\times C).
\]
If at most one connected component carries marks, then
\[
 \HC(A\times P\times Y)\quad\Longleftrightarrow\quad\HC(Y).
\]
The latter equivalence also holds if $Y_0$ is empty, in which
case both assertions hold. Over a number field the same conclusions
hold for $\TC_\ell$ at each prime, with the first right hand side
read on the Betti side if no model for $C$ has been chosen.
\end{thm}
\begin{proof}\label{proof:loc8}
Theorem~\ref{intro:rm} removes $A$. For sufficiency decompose each
used K3 cohomology into Tate lines and $T(S_j)$ by algebraic
projectors. Use Lemma~\ref{ell:types} to replace each chosen
transcendental summand by the indicated tensor, embedding the
symmetric squares in the full tensor squares with the projector
just described. Besides Tate factors a typical term is then a
summand of
\[
 H^*(Y_0)\otimes\bigotimes_{i\in I}V_{F_i}
             \otimes\bigotimes_{v} V_{E_v}^{\otimes d_v}.
\]
Here $I$ indexes the chosen marks, $v$ runs through the vertices
and $d_v$ counts all slots at $v$, including those supplied by
$P$. By construction the lifted $\mathfrak{sl}(V_{E_v})$ acts
only on the last tensor power at $v$. In particular the joint
group on all factors has these distinct simple ideals, since its
projection on the elliptic factors does. The invariant tensors
at each vertex vanish for odd $d_v$ and for even $d_v$ are
spanned by products of the alternating pair tensor
\cite[\S10.3]{KP}. Each such product spans a Tate line and is
algebraic by the degree-one part of the diagonal. Take a rational
basis from these products. Expansion in these bases expresses a
Hodge class with coefficients which are Hodge classes on
$Y_0\times C$ up to Tate twists, using units at omitted marks.
Indeed every basis tensor has the same Hodge type for fixed
$(d_v)_v$. The degree projectors, the inverse correspondences and
the isogenies identifying repeated elliptic slots are algebraic.
This proves sufficiency.

Conversely, fix a K\"unneth summand of $H^*(Y_0\times C)$ in
which the degree-one elliptic slots are indexed by $I$.
The other elliptic slots are Tate lines. We construct an
algebraically split embedding up to twist of
\[
                H^*(Y_0)\otimes\bigotimes_{i\in I} V_{F_i}
                \quad\text{into}\quad H^*(P\times Y).
\]
In each component choose a root $r$ and a spanning tree. Take the
sum modulo two of the paths from the vertices of the selected
marks to $r$, including a path for each mark. Use exactly the tree
edges with coefficient one. If a component has an odd number of
selected marks, use also a single degree-one slot in $P$ at $r$.
The number of non-CM slots at every vertex is now even. Indeed
the boundary of the chosen edges modulo two is the sum of the
marked vertices plus the number of selected marks times $r$,
with multiplicity. This procedure uses each K3 position at most
once, needs no loop and uses at most one elliptic position per
component.

Pair these non-CM slots at each vertex. For a pair insert the
tensor $e\otimes f-f\otimes e$ in a basis normalized by
$\langle e,f\rangle=1$ for the cup product with values in
$\Q(-1)$. Its insertion is the diagonal component up to sign and
its retraction is half the cup pairing, since
\[
     \tfrac12\bigl(\langle e,f\rangle-\langle f,e\rangle\bigr)=1 .
\]
Thus $b$ pairs insert a Tate factor $\Q(-b)$. Put the two slots
of each selected edge or mark together by Lemma~\ref{ell:types},
and use unit classes on the remaining positions. The reverse
permutation, inverse correspondences, evaluation at points on
unused positions and the displayed contractions give a left
inverse. Using inverse permutations accounts for the signs of
odd-degree interchanges. Hence algebraicity on $P\times Y$
implies algebraicity on the chosen summand, proving necessity.

If at most one component carries marks, no slot in $P$ is needed
for a Hodge class. Indeed $H^{\rm odd}(Y_0)=0$, so $|I|$ must
be even. The same embedding then uses $Y$ alone. This proves
$\HC(Y)\Rightarrow\HC(Y_0\times C)$ in this case, and restriction
at a point gives the other required implication from the full
product to $Y$. If $Y_0$ is empty, the divisor argument for CM
elliptic curves proves $\HC(C)$. For the arithmetic claims apply
the comparison and descent of Section~\ref{sec:main} to the
original products, and to $Y_0\times C$ if defined over a number
field. In particular no field of definition for the intermediate
surface $B$ of Lemma~\ref{ell:types} is needed.
\end{proof}

\begin{cor}\label{ell:fixed}
The equivalence with $Y$ in Theorem~\ref{ell:graph} holds if
$P$ has at most one isogeny class, if $Y=S^m$ for any single
projective K3 surface, or if $Y$ has at most two factors.
\end{cor}
\begin{proof}\label{proof:loc9}
Every component has a root. In a power of one surface any marks
occur at the same vertex by Lemma~\ref{ell:types}. With at most
two positions, two marked components exhaust all positions.
\end{proof}

There is also a formulation entirely in terms of K3 products.
For each even subset $I$ of the marks fix any partition $\Pi_I$
into pairs. Include the empty subset. Then $\HC(Y_0\times C)$ is
equivalent to the finite list of assertions
\[
       \HC\left(Y_0\times
         \prod_{\{i,j\}\in\Pi_I}\Km(F_i\times F_j)\right).
\]
Indeed the blow-up at the sixteen two-torsion points and the
degree-two quotient identify the second cohomology of each
Kummer surface with that of $F_i\times F_j$ plus sixteen Tate
lines by algebraic maps in both directions. The involution acts
trivially on the second cohomology of the blow-up, and averaging
gives the inverse after projection. The other Kummer degrees are
Tate or zero. In particular $V_{F_i}\otimes V_{F_j}$ is an
algebraic direct summand. These descriptions give one implication
by restriction to summands of $Y_0\times C$ and the other by the
evenness of $|I|$. No assertion about all powers of the original
K3 product is required.

\subsection{Which CM labels can contribute mixed classes?}
A field test reduces the number of necessary marks. For every
unused position $S_j$ put $D_j=\End_{\rm HS}T(S_j)$.
Retain a mark labelled by $F$ only if the imaginary quadratic
field $K_F=\End^0(F)$ embeds in some $D_j$. Denote the product
of the retained curves by $C_1$, keeping the original
multiplicities.

\begin{prop}\label{ell:fields}
In Theorem~\ref{ell:graph} one may replace $C$ by $C_1$ and
test the condition on marked components using only retained
marks. In particular, if every $D_j$ is totally real, then
\[
             \HC(A\times P\times Y)\iff\HC(Y_0)\iff\HC(Y).
\]
The corresponding fixed-product equivalences for $\TC_\ell$
hold over number fields.
\end{prop}
\begin{proof}\label{proof:loc10}
First, $T(S_j)$ is simple by polarizability, uniqueness of the
$(2,0)$ line and absence of rational classes of type $(1,1)$.
An endomorphism killing the period line cannot be invertible,
hence vanishes by simplicity. Action on that line therefore
embeds $D_j$ into $\C$ and makes it a number field.

Write $G_0$ for the Hodge group on the sum of the unused
transcendental spaces and $Z_0$ for its connected center.
Since the centralizer algebra on each $T(S_j)$ is $D_j$, the
action gives an inclusion of tori
\[
                    Z_0\lhook\joinrel\longrightarrow
                    \prod_j\Res_{D_j/\Q}\mathbb G_m .
\]
Indeed commutation is given by linear equations over $\Q$,
and the joint representation is faithful. Pass to rational
cocharacter spaces over a finite Galois splitting field $L$
containing the normal closures of these fields and all $K_F$.
Writing $\Gamma=\operatorname{Gal}(L/\Q)$, the target becomes
the sum of the permutation modules on $\Hom(D_j,L)$.
The sign character $\chi_K$ of an imaginary quadratic extension
$K$ occurs in such a module only if $K$ embeds in $D_j$.
For a fixed embedding $D_j\subset L$, the coefficient at its
coset in a $\chi_K$-eigenvector must be fixed by
$\operatorname{Gal}(L/D_j)$. A nonzero eigenvector has a nonzero
coefficient at every coset by transitivity. Thus that stabilizer
lies in $\ker\chi_K$, which gives the asserted inclusion of
fields.

For a CM elliptic class with field $K$ the Hodge group is the
norm-one torus, with rational cocharacter module $\chi_K$.
Two CM elliptic curves with the same field are isogenous, since
their lattices, after scaling, are commensurable in that field.
Group the discarded curves by field and write $C=C_1\times C_2$.
The connected center of the group for $Y_0\times C_1$ embeds
in $Z_0$ times the tori of the retained classes. Its cocharacters
therefore contain none of the characters of the discarded
classes. To see the resulting independence, the joint Hodge
group surjects onto each projected group and induces surjections
on their connected centers. The latter follows by decomposing
the reductive Lie algebras into centers and derived algebras.
On rational cocharacters a submodule surjecting to both sides
with no common irreducible constituent is the full direct sum,
by semisimplicity for the finite group $\Gamma$. The derived
group acts trivially on $C_2$. Thus invariants on
$Y_0\times C_1\times C_2$ factor as tensor products of invariants
on $Y_0\times C_1$ and on $C_2$. The latter are generated by
divisors. This proves $\HC(Y_0\times C)\iff\HC(Y_0\times C_1)$.

In the tree construction of Theorem~\ref{ell:graph} one now
needs only subsets of retained marks. All discarded positions
may be filled with unit classes. Evenness again removes $P$
if at most one component has retained marks. If $C_1$ is empty
the remaining product is $Y_0$. The number-field assertion
follows by Section~\ref{sec:main}.
\end{proof}

\section{A transfer criterion for Dwork quintics}\label{sec:dwork}
We record exactly what the preceding results give for a family with a four-dimensional Calabi--Yau summand. The geometric statements below are hypotheses on the family, so the argument can be applied without referring to unpublished decompositions.

Let $D_t$ be the smooth projective hypersurface
$\sum_{i=1}^5 x_i^5=5t\prod_i x_i$ in $\PP^4$, with $t\ne0$ and $t^5\ne1$. Let $W_t$ be a specified smooth projective model of the quotient by the group of diagonal fifth roots of unity with product one modulo scalars. Take a finite list of parameters and put $V_t=H^3(W_t)$. Work in the Betti realization for Hodge and in the geometric $\ell$-adic realization for Tate. Assume the following conditions on this list.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item The even cohomology of both threefolds is algebraic, their only odd degree is three, and $V_t$ has rank four with Hodge numbers $(1,1,1,1)$. In the arithmetic application all data are defined over a number field, allowing a finite extension.
\item Rational algebraic correspondences, inverse on the displayed groups, realize
\[
 H^3(D_t)\simeq V_t\oplus H^1(P_{3,t})(-1)^{\oplus20}
                    \oplus H^1(P_{4,t})(-1)^{\oplus30}.
\]
The $P_{v,t}$ are abelian surfaces. For the fixed-product K3 equivalence in Corollary~\ref{cor:dwork} assume each is simple with real quadratic endomorphism field. Theorem~\ref{thm:actual} dispenses with this requirement for a single K3 surface. For the application of Corollary~\ref{intro:cm} these extra restrictions are unnecessary.
\item The joint Hodge group on the $V_t$ is $\prod_t\Sp(V_t)$ in the Hodge application. In the arithmetic application suppose that the derived group of connected algebraic monodromy on the $V_t$ is this product over $\Q_\ell$.
\end{enumerate}
Here the index $t$ occurs once for each distinct position before repetitions. A dependence between two mirror summands requires a separate analysis if the specified product hypothesis fails.

\begin{cor}\label{cor:dwork}
Under conditions \textup{(1)--(3)}, for every choice of nonnegative multiplicities put
\[
                X=\prod_t D_t^{m_t}\times W_t^{n_t}.
\]
For $Y$ as in Theorem~\ref{intro:rm}, with the specified simple real multiplication surfaces on the original factors, the respective implications are equivalences:
\[
       \HC(X\times Y)\iff\HC(Y),\qquad
       \TC_\ell(X\times Y)\iff\TC_\ell(Y).
\]
For $Y$ as in Corollary~\ref{intro:cm}, with its hypotheses in force, both assertions on $X\times Y$ hold in their respective realizations, without the simplicity restriction. Both applications permit arbitrary geometric coincidences among the auxiliary surfaces.
\end{cor}
\begin{proof}\label{proof:loc11}
It suffices to separate the symplectic ideals from the auxiliary cohomology, generated by the $H^1$ of the abelian varieties and the $H^2$ of each K3 surface. On the Hodge side take the joint Hodge group. On the arithmetic side pass to connected monodromy on the direct sum including the Tate line. The latter group is reductive, since each mirror representation is irreducible for its derived group and the remaining representations are semisimple by the Mumford--Tate results of Sections~\ref{sec:main} and~\ref{sec:aux}. Each $\mathfrak{sp}(V_t)$ lifts to a simple ideal acting on that mirror alone among the mirror positions. Its adjoint action, as a subrepresentation of $\End V_t$, contains the extreme weight difference three for the Hodge cocharacter. Indeed for an extreme vector $v$ the map $x\mapsto\langle x,v\rangle v$ belongs to $\mathfrak{sp}(V_t)$ and maps the opposite extreme line to its partner. In the arithmetic case this same statement holds for the Hodge--Tate grading after restriction at a place over $\ell$, by the Hodge--Tate comparison \cite[Corollary~1.8]{Sch}. The projection from the lifted ideal to $\mathfrak{sp}(V_t)$ is equivariant under conjugation, since the connected group preserves its simple ideals. Thus any nonzero action on one auxiliary generator would inject the adjoint representation into its endomorphisms. The weights there have absolute value at most two on $H^2$ and at most one on $H^1$, a contradiction in either realization. For the arithmetic argument this uses functoriality of the Hodge--Tate decomposition for maps of local Galois representations. Each symplectic group therefore acts on its own positions alone.

All even summands have rational algebraic projectors obtained by inverting cup-product matrices in complementary degrees. Subtraction from the diagonal gives the middle projector. The surviving mirror tensors are generated by pairings by \cite[\S10.3]{KP}, realized by the middle diagonal on equal labels. In the remaining tensor slots the twist is exactly the one making their weight zero. Apply Theorem~\ref{intro:rm} to the product of $Y$ with the necessary powers of the $P_{v,t}$, or Corollary~\ref{intro:cm} to that whole abelian product. First cohomology slots are isolated by interpolation in $[2]^*$. Composing the correspondences gives the required classes, using normalized trace for descent over number fields. Conversely pullback from $Y$ followed by restriction at a point of $X$ is the identity. Over a number field a closed point divided by its degree gives the same argument.
\end{proof}

\subsection{Rational members of the pencil}\label{sec:rational}
Here and in the appendix take the split mirror model of
\cite[\S2]{Monodromy}. It resolves the quotient by
$H=\ker(\mu_5^5\xrightarrow{\prod}\mu_5)/\mu_5$, using the
consecutive-sum subdivision, and compactifies the torus
$\prod y_i=1,\ \sum y_i=5t$. Its even cohomology is algebraic
and its odd part is $V_t$ as in \cite[Lemma~2.1]{Monodromy}.
For $D_t$ weak Lefschetz and duality give the even classes as the
powers of the hyperplane, and $H^1=H^5=0$.

\begin{thm}\label{thm:actual}
Take any finite list of distinct $t\in\Q\setminus\{0,1\}$, arbitrary
$m_t,n_t\ge0$, any product $P$ of non-CM elliptic curves, and
one projective K3 surface $S$. Write
\[
    X=\prod_t(D_t^{m_t}\times W_t^{n_t}).
\]
Using the arithmetic monodromy assertion of
\cite[Theorem~A]{Monodromy}, one obtains for every prime $\ell$
over number fields
\[
                       \TC_\ell(X\times P\times S).
\]
For $\HC(X_\C\times P\times S)$ over the complex numbers we use
in addition the period implication below. In the latter assertion
$P$ and $S$ may be defined just over $\C$.
The statements still hold with $S$ omitted. There are no
pairwise separation conditions or exclusions at $-1$.

With the CM and fourfold inputs of Corollary~\ref{intro:cm}, replace
$P\times S$ by the product of the following factors, with arbitrary
repetitions:
\begin{enumerate}
\item abelian varieties as in that corollary and curves of genus at most three,
\item projective K3 surfaces satisfying \eqref{eq:embed},
\item smooth Fermat hypersurfaces of arbitrary degrees and dimensions.
\end{enumerate}
In this last version one can also include the original and mirror at zero.
\end{thm}
\begin{proof}\label{proof:loc12}
The appendix supplies a cohomological splitting by algebraic
correspondences. We give an argument for the only property of its two
surfaces that we need. For every parameter in the statement each
$P_{v,t}$ is either simple with endomorphism field $\Q(\sqrt5)$
or isogenous to a square of a non-CM elliptic curve.

Indeed write $t=a/b$ in lowest terms. There is a prime $p\ne5$
dividing $a^5-b^5$. At $-1$ take two. Otherwise
$\Phi=(a^5-b^5)/(a-b)\ge\max(|a|,b)^4/2>5$ for $b>0$,
using $(|a|^5+b^5)/(|a|+b)$ for negative $a$. Modulo five
$\Phi\equiv(a-b)^4$, and for $5\mid a-b$ one has
$\Phi\equiv5b^4\bmod25$. A prime divisor away from five is
therefore available and $s=t^5$ specializes to $1$.

On the degree-five cover \eqref{orig:models} the two colliding
marks $1,s$ have total order $v+(5-v)=5$. After semistable
extension the marked line has two components meeting in one node.
Each component cover is connected by total ramification at a mark.
At the node the normalization has five branches, since the local
equation, up to fifth powers and a strictly henselian unit, is
$Y^5=z^5$ for a local branch parameter $z$. Explicitly, write
$z=x-1$ and $zw=s-1$, so $x-s=z(1-w)$, and the other factors
are units. Their fifth roots exist in the strict henselization.
Component valuations can be removed after ramification of degree
divisible by five. This is the tame normalization calculation in
\cite[Theorem~3.4 and Proposition~4.5]{BW}. Resolving thickness
subdivides edges, so the first Betti number is $5-2+1=4$.
Gluing line bundles gives one torus coordinate per edge modulo
rescaling at each vertex and the common scalar, so this is the
toric rank of the Jacobian \cite[Ch.~9]{BLR}. Its isogeny to
$P_{v,t}^2$ gives toric rank two on $P_{v,t}$. The argument uses
the degree-five cover even at two.

After defining the endomorphisms over a common extension they act
on the rational cocharacters of this torus by the N\'eron mapping
property. For a simple surface the division algebra acts faithfully
since the action is unital. Its dimension divides two, and it
contains $\Q(\sqrt5)$ by the deck action, giving equality. If the
surface splits, each elliptic factor has toric rank one by additivity,
so its endomorphism algebra is $\Q$ by the same argument. Two
nonisogenous such factors would have product algebra $\Q\times\Q$,
which admits no unital map from $\Q(\sqrt5)$. This proves the assertion.

For the arithmetic group on the distinct $V_t$ the cited monodromy
statement gives the common-similitude group, whose derived group is
$J=\prod_t\Sp(V_t)$. We spell out the Hodge alternative. In
\cite[Theorem~7.3 and \S8.1]{Orbit} use the following period
implication for the direct sum of the $V_t$ and a Tate line. In
algebraic de Rham and rational Betti bases, every polynomial over
$\overline\Q$ vanishing at the comparison matrix $P_0$ vanishes
at $gP_0$ for $g\in J(\C)$. The required inclusion of $J$ in
the group of that assertion uses the monodromy statement at two
and faithful scalar extension. The derived action is trivial on
the additional line, which can be realized in $H^2(\PP^1)$.

Here is a direct deduction from just this implication. Put
$V=\bigoplus_t V_t$ and $\mathfrak h=\Lie\Hg(V)\subset\Lie J$.
For a nonempty list choose a generator $w$ of the top exterior
power of $\mathfrak h$, viewed inside $\bigwedge^{\dim\mathfrak h}\End(V)$.
Its rational line is fixed pointwise by the compact connected
Hodge circle, so $w$ has type $(0,0)$. The condition on $P_0$
that $P_0^{-1}w$ in the induced representation belongs to
$F^0_{\rm dR}$ is polynomial after clearing determinants, since
the filtration is defined over $\overline\Q$. By the period
implication $g^{-1}w$ lies in $F^0$ for every $g\in J(\Q)$,
hence in $\overline{F^0}$ by rationality. These translates are
all of type $(0,0)$. Their rational span is stable under $J$ by
density of rational points of the split group, using its open cell.
The kernel on that span contains the Hodge circle. Its Lie ideal
projects nontrivially on every factor because each $V_t$ has a
$(3,0)$ line. Thus the ideal is the whole sum, and $J$ fixes $w$.
The kernel of $x\mapsto x\wedge w$ inside $\End(V)$ recovers
$\mathfrak h$, which is therefore an ideal of $\Lie J$. Its
projections are again all nonzero. This proves $\Hg(V)=J$.
The empty list requires no group assertion.

We can now use the proof of Corollary~\ref{cor:dwork} with
Proposition~\ref{prop:ellK3} in place of its simple-surface
hypothesis. In particular a coincidence at two original positions
only repeats an abelian factor. The first assertion follows.
For the more general list use the last part of
Proposition~\ref{prop:ellK3} and the retractions below. At zero
$D_0$ is a Fermat hypersurface and the middle part of $W_0$
is a retract of its cohomology by Lemma~\ref{orig:mirror}. The
algebraicity of the remaining cohomology gives the result there.
\end{proof}

\subsection{Keeping the K3 product fixed in the pencil}
\begin{cor}\label{ell:pencil}
Let $X,P$ be as in Theorem~\ref{thm:actual} and $Y$ any finite
product of projective K3 surfaces. Form $P^+$ by adjoining to
$P$ one representative of every non-CM elliptic isogeny class
in the surfaces $P_{v,t}$ for which $m_t>0$. Construct the graph
of Section~\ref{sec:ellgraph} for $P^+,Y$. Keep only the marks
of Proposition~\ref{ell:fields}. If at most one
component carries retained marks or $Y_0$ is empty, then, with the respective
monodromy and period inputs of Theorem~\ref{thm:actual},
\[
 \TC_\ell(X\times P\times Y)\iff\TC_\ell(Y),\qquad
 \HC(X_\C\times P_\C\times Y_\C)\iff\HC(Y_\C).
\]
In particular this applies to $Y=S^m$ for every $m$, to every
product of two projective K3 surfaces, and to arbitrary $Y$ when
$P^+$ has at most one isogeny class. Without a graph restriction,
$\HC(Y_0\times C_1)$ suffices for the respective conclusions on the
full product. The CM and fourfold hypotheses of
Corollary~\ref{intro:cm} are unnecessary.
\end{cor}
\begin{proof}\label{proof:loc13}
The proof of Theorem~\ref{thm:actual} gives precisely the two
possibilities for each auxiliary abelian surface. In any given
K\"unneth summand the proof of Corollary~\ref{cor:dwork} removes
the mirror pairings and leaves a summand on a product of $Y$,
an admissible variety and powers of the classes in $P^+$.
One may enlarge each such power so that every class of $P^+$
occurs, then restrict at points on the additional factors. This
keeps the graph unchanged while treating every choice of slots.
Apply Theorem~\ref{ell:graph}, Corollary~\ref{ell:fixed} and
Proposition~\ref{ell:fields}.
The comparison for the auxiliary product is that of
Section~\ref{sec:main}, so the Tate implication does not use the
period input. Restriction at a point, or at a zero-cycle of degree
one with rational coefficients, proves necessity.
\end{proof}

For instance, take $Y=S_1\times S_2$ with
$\dim T(S_1)\ne\dim T(S_2)$. Each $T(S_i)$ is simple. Indeed in
any nontrivial splitting of a polarizable Hodge structure with
$h^{2,0}=1$, one summand would have only type $(1,1)$, excluded
here by the divisor theorem. Thus
\[
  \big(T(S_1)\otimes T(S_2)\big)^{2,2}_{\Q}
       \simeq\Hom_{\rm HS}\big(T(S_1),T(S_2)\big)=0
\]
by the nondegenerate cup product. All other Hodge classes come
from the algebraic summands. This proves both assertions for
these two surfaces under the respective inputs on the pencil.
For equal ranks the same argument applies whenever the indicated
Hom vanishes. An arbitrary Hodge isomorphism of equal-rank
transcendental lattices over $\Q$ need not be an isometry, so
Buskin's theorem alone does not settle that remaining case.

\subsection{A finite test for all powers of one K3 surface}
Let $S$ now be fixed. There is a useful distinction between the
number of quintic factors, which is unrestricted, and the
tensor degree at which additional K3 classes first occur.
Put $T=T(S)$ and $D=\End_{\rm HS}T$.

\begin{cor}\label{ell:powers}
Under the respective hypotheses on the pencil in
Corollary~\ref{ell:pencil}, consider $X\times P\times S^m$.
If $D$ is a CM field, the Hodge or Tate assertion holds for every
$m$. If $D$ is totally real put $r=\dim_D T$. Then, in each
realization, the assertion for all $m$ is equivalent to the
following two rational cycle tests:
\begin{enumerate}[leftmargin=*]
\item The Hodge endomorphisms in $D$ are represented on $T$
by correspondences on $S\times S$.
\item The exceptional determinant space
$\bigwedge_D^r T$ in $T^{\otimes r}$ is algebraic on $S^r$.
\end{enumerate}
For $m<r$ the first test suffices. In particular, if $D=\Q$
the assertion holds for $m<22-\rho(S)$, and for all powers
it suffices to realize one nonzero determinant class on
$S^{22-\rho(S)}$.
\end{cor}
\begin{proof}\label{proof:loc14}
By Corollary~\ref{ell:pencil} and Section~\ref{sec:main} the
only question is $\HC(S^m)$. For a CM endomorphism field use
\cite[Corollary~2.3]{VarP}. For a totally real field, over
$\C$ decompose $T_\C=\bigoplus_{\sigma:D\hookrightarrow\C}T_\sigma$.
The determinant space in the statement is the rational subspace
whose complexification is
$\bigoplus_\sigma\bigwedge^r T_\sigma$, embedded by
antisymmetrization in the respective tensor powers. It is
defined over $\Q$ by descent, since the sum over embeddings is
Galois stable over a normal closure. By
\cite[Theorems~2.14 and 2.16]{VarP} the Hodge tensors in the
tensor powers of $T$ are generated by the tensors of degree
two and this exceptional space, using tensor products and
permutations. The degree-two space is $D$ by cup-product
duality. The algebraic projectors onto $T$ and the Tate summands
of $H^*(S)$ identify these tests with the indicated
correspondences and classes. In degree below $r$ the determinant
cannot occur. Conversely algebraicity on all powers includes
both indicated degrees. When $D=\Q$, the first test is
represented by the projected diagonal and the determinant has
dimension one. Since $b_2(S)=22$ this gives the stated bound.
\end{proof}

\subsection{A single K3 surface with arbitrary elliptic factors}
\label{sec:cmell}
The field test leaves open the possibility that a CM elliptic
character couples to a K3 transcendental class. For a single
remaining surface, the multiplicity of the period line constrains
this coupling enough to treat it geometrically.

We first spell out a consequence of Floccari's theorem
\cite[Theorem~5.11]{FloK}. It gives algebraicity of the
Kuga--Satake embedding and the Hodge conjecture on every power
of a projective K3 surface $S$ whenever
\[
                (T(S),q_S)\hookrightarrow U^3\oplus\langle -a\rangle
                   \quad(a\in\Z_{>0})
\]
is an isometric embedding over $\Q$. This condition uses the
unscaled form and a larger target than \eqref{eq:embed}. It
always holds for $\rho(S)\ge17$. Indeed in rank at most three
use the doubling construction preceding
Proposition~\ref{prop:ellK3}. In rank four split off a negative
rational line and embed the remaining three-space in $U^3$.
In rank five the signature is $(2,3)$, so Meyer's theorem
\cite[Ch.~IV, p.~43]{SerQ} splits off a hyperbolic plane over
$\Q$. In the remaining space of signature $(1,2)$ split off a
negative line and embed the remaining two-space in $U^2$.
Rescaling a generator of the negative line clears its
denominator. Thus Corollary~\ref{ell:powers} also gives the
mixed assertions on all powers whenever $\rho(S)\ge17$, under
the respective inputs on the pencil.

\begin{lem}\label{ell:singleCM}
For any projective complex K3 surface $S$ and any product $C'$
of CM elliptic curves one has $\HC(S\times C')$.
\end{lem}
\begin{proof}\label{proof:loc15}
Use algebraic projectors on $S$. The Tate summands reduce to
the divisor calculation for $C'$. If a Hodge class involving
$T=T(S)$ is nonzero, cup-product duality gives a nonzero Hodge
map from $T$ to the cohomology of $C'$ up to Tate twist.
Concretely a class in $T\otimes H^{2k-2}(C')$ of type $(k,k)$
gives $T\to H^{2k-2}(C')(k-2)$. This is injective by simplicity.

The Hodge group of $C'$ is the product of the norm-one tori,
one for each distinct CM field, by the argument following
Corollary~\ref{intro:cm}. Write $x_i$ for a generator of the
character group of the $i$-th torus over a splitting field,
oriented to have circle weight one. The Galois group $\Gamma$
of the compositum of the imaginary quadratic fields acts by
$g x_i=\epsilon_i(g)x_i$ for distinct quadratic characters
$\epsilon_i$. Since $T$ has just been realized as a simple
rational representation of this torus, its weights are one
Galois orbit of multiplicity one. Indeed over the splitting
field the sum of an orbit descends, and in a weight space of
multiplicity greater than one a line defined over the stabilizer
field and its conjugates would descend to a proper submodule.

Choose the weight $x=\sum_i n_i x_i$ on the $(2,0)$ line,
with $n_i\in\Z$, and put $d=\dim_\Q T$. The circle weights
of the orbit are $2,-2$ once each and zero otherwise. By
orthogonality of the distinct characters,
\[
 \sum_i n_i^2=\frac1{|\Gamma|}\sum_{g\in\Gamma}
       \left(\sum_i n_i\epsilon_i(g)\right)^2=\frac8d .
\]
The orbit size is a power of two and $d\ge2$. The case $d=8$
would give a single coefficient $\pm1$, incompatible with
circle weight two. For $d=2$ only one coefficient can be
nonzero, since two distinct quadratic characters give at least
four sign patterns on their two coordinates. For $d=4$ the
sum of squares is two. Consequently $x=2x_i$ or $x=x_i+x_j$
with $i\ne j$. These restrictions use neither independence of
all sign choices nor a conjecture on CM abelian varieties.

Let $B$ be the Kuga--Satake variety constructed on $T$.
Since $d\le4$, the result at the start of this subsection and
\cite[Remark~3.4]{FloK} give an algebraic embedding
\[
                         \mu:T\longrightarrow H^1(B)^{\otimes2}.
\]
The action on $T$ gives a homomorphism from the Hodge group
of $B$ onto that of $T$ with finite kernel, by restricting the
Mumford--Tate isogeny of \cite[Remark~3.2]{FloK} to the Hodge
groups. Indeed the morphism carries the Hodge circle to the
one defining $T$. In the joint Hodge group on $B$ and $C'$
the projection onto the group of $C'$ thus has finite kernel,
because an element trivial on $C'$ fixes $T$. The joint group
is connected and hence a torus isogenous to that of $C'$.

Accordingly its rational character space is identified with
the span of the $x_i$. Every weight of $H^1(B)$ lies in the
rational span of the orbit of $x$, since that orbit spans the
character space of the faithful image acting on $T$ and the
kernel on the $B$ side is finite. In the case $x=2x_i$ the
weight must be $\pm x_i$. In the other case a weight
$u x_i+v x_j$ has $|u+v|=|u-v|=1$, since all its conjugates
have circle weights $\pm1$. Thus it is one of
$\pm x_i,\pm x_j$. Equality of characters after rationalization
is equality of characters on a torus, whose character lattice is
torsion-free. Galois descent on each orbit therefore identifies
$H^1(B)$ with a sum of the corresponding elliptic first
cohomologies. Equivalently one may solve the linear intertwining
equations over $\Q$, as in Lemma~\ref{lem:isom}. It follows that
$B$ is isogenous to a product of CM elliptic curves.

For completeness, $\mu$ admits an algebraic left inverse on
cohomology. Use the cup product on $T$ with the polarization
sign and the tensor product of polarizations on $H^1(B)$.
The adjoint $\mu^\dagger$ is algebraic by transposing the
correspondence and projecting to $T$. On each $H^1(B)$ slot
the form is cup product followed by integration against
$h^{\dim B-1}$ for an ample class $h$. The inverse form on $T$
is given by the projected diagonal. The operator
$\mu^\dagger\mu$ is invertible because the restricted
polarization is nondegenerate. Cayley--Hamilton makes its
inverse a rational polynomial in that operator. Now
$\HC(B^2\times C')$ follows from the divisor calculation for
CM elliptic curves. Apply $\mu$ to the class under consideration
and return by $(\mu^\dagger\mu)^{-1}\mu^\dagger$. This proves
the lemma.
\end{proof}

\begin{cor}\label{ell:three}
In Theorem~\ref{ell:graph} both cycle assertions on the full
product hold when $Y_0$ has at most one factor, even with
additional arbitrary CM elliptic factors. In particular a single
arbitrary K3 surface may be combined with any product of elliptic
curves. Moreover the equivalence with $Y$ holds for up to three
arbitrary K3 positions when $P$ is non-CM. These conclusions
extend to Corollary~\ref{ell:pencil} with its respective inputs.
\end{cor}
\begin{proof}\label{proof:loc16}
Additional CM elliptic factors are carried along unchanged in
the sufficiency argument of Theorem~\ref{ell:graph}, since all
the split simple ideals act trivially on them. The remaining
product is a product of CM elliptic curves with at most one K3
surface. Apply Lemma~\ref{ell:singleCM} and the comparison of
Section~\ref{sec:main}. For three positions, if at least two
components have marks then at most one K3 position remains.
Otherwise the equivalence is already given by
Theorem~\ref{ell:graph}. For the pencil use the same enlargement
by $P^+$ as in Corollary~\ref{ell:pencil}.
\end{proof}

\subsection{Central characters on a fixed product}\label{mix:central}
We now retain the multiplicity of each field in the graph. The
role of a determinant depends on the available tensor positions.
In particular two distinct imaginary quadratic fields can lower
the first relevant degree by a factor of two.

Let $R=\prod_j S_j$ be any product of projective K3 surfaces,
$C$ any product of CM elliptic curves, and put
\[
 T_j=T(S_j),\quad D_j=\End_{\rm HS} T_j,\quad
 d_j=\dim_\Q T_j,\quad e_j=[D_j:\Q],\quad r_j=d_j/e_j .
\]
Identify $D_j$ with its image under the embedding $\tau_j$ on
$H^{2,0}$. Write $x_K$ for the character of $H^{1,0}$ of an
elliptic curve $F_K$ with endomorphism field $K$, written
additively. The other character is $-x_K$. In a tensor of
degree-one elliptic slots let $m_K$ be the number of $x_K$
minus the number of $-x_K$.

\begin{lem}\label{mix:bound}
Suppose a Hodge tensor has a nonzero component using the
transcendental positions $J$, with elliptic multiplicities $m_K$
as above. For suitable embeddings $\sigma_j:D_j\to L$ into a
common Galois splitting field $L$, with $\Gamma=\operatorname{Gal}(L/\Q)$,
one has for every $g\in\Gamma$
\begin{equation}\label{mix:matrix}
 \sum_K m_K\epsilon_K(g)+\sum_{j\in J}\frac{2}{r_j}
  \big({\bf1}_{g\tau_j=\sigma_j}-{\bf1}_{g\bar\tau_j=\sigma_j}\big)=0 .
\end{equation}
Here $\epsilon_K$ is the sign of restriction to $K$. In particular
\begin{equation}\label{mix:boundeq}
 \sum_K m_K\equiv0\pmod2,\qquad
 m_K=-\sum_{\substack{j\in J\\K\subset D_j}}
                s_{j,K}\,\frac4{d_j},
 \qquad s_{j,K}\in\{1,-1\}.
\end{equation}
The sign is positive for $\sigma_j|_K=\tau_j|_K$.
\end{lem}
\begin{proof}\label{proof:loc17}
Take the joint Hodge group $G$ of the transcendental and elliptic
spaces. In the rational cocharacter space of its connected center
let $\nu$ be the image of the complexified Hodge circle under
$G\to G/G^{\rm der}$, lifted through the central isogeny.
We use the convention that the circle has exponent $p-q$.
The isogeny makes the lift unique over $\Q$. Include the splitting
fields of these tori in $L$. The conjugates of $\nu$ span the
central cocharacter space. Otherwise the subtorus defined by their
span would have a proper rational inverse image in $G$ containing
the circle.

The decomposition by embeddings of $D_j$ has mutually inequivalent
irreducible summands $T_{j,\sigma}$ of dimension $r_j$. Indeed the
commutant after scalar extension is the product of one scalar
algebra per embedding by Proposition~\ref{ell:fields} and its
proof. Each summand is stable under $G$ and its determinant kills
$G^{\rm der}$. The central scalar character on it therefore pairs
with $\nu$ as the sum of its circle exponents divided by $r_j$.
Only the two period lines contribute. Pairing with $g\nu$ replaces
$\sigma$ by $g^{-1}\sigma$. An invariant has trivial central
character on every nonzero component, giving \eqref{mix:matrix}.
Parity follows from the even degrees of $R$. Multiply by
$\epsilon_K(g)$ and average over $\Gamma$. The two indicator sets
are cosets of size $|\Gamma|/e_j$. Each average vanishes unless
$\epsilon_K$ is trivial on the stabilizer, precisely when
$K\subset D_j$. In that case complex conjugation changes the
sign, giving $4s_{j,K}/d_j$. Orthogonality gives the result.
\end{proof}

\begin{prop}\label{mix:budget}
In Theorem~\ref{ell:graph} take $R=Y_0$. For every even-sum
vector $m$ satisfying \eqref{mix:matrix} for some $J,\sigma_j$
and $|m_K|\le c_K$, the number of marks of field $K$, perform
the following test. Can one choose $|m_K|$ marks of each field
so that every connected component has an even total number of
chosen marks? If every answer is positive, both equivalences
with $Y$ hold. In particular this applies when
\[
 b_K=\sum_{j:K\subset D_j}4/d_j<2\quad\text{for all }K,
 \qquad \#\{K:b_K\ge1\}\le1 .
\]
These criteria also suffice in Corollary~\ref{ell:pencil} using
its enlarged graph.
\end{prop}
\begin{proof}\label{proof:loc18}
After scalar extension, the two lines in each elliptic slot can
be selected by linear combinations of algebraic CM endomorphisms.
Opposite lines of the same field pair perfectly by cup product
after isogeny. Contract such pairs and insert them back by
the projected diagonal, normalizing the nonzero scalar. Thus one
need recover only $|m_K|$ slots per field. Transport these by
isogenies to the chosen marks. The spanning tree construction in
Theorem~\ref{ell:graph} then uses no slot of $P$. The resulting
invariant on $Y$ is algebraic over the coefficient extension if
$\HC(Y)$ holds, because invariants of a rational group commute
with extension. Apply the retraction and descend by equality
of rational subspaces after scalar extension. For the numerical
criterion only $m=0$ is possible by \eqref{mix:boundeq}. Comparison
and the argument of Corollary~\ref{ell:pencil} finish the proof.
\end{proof}

This is a finite sufficient test given the embedded fields and graph.
It need not detect failure of the cycle assertion when the answer
is negative. In particular \eqref{mix:matrix} only tests the center.
An unlimited number of repeated factors is allowed. For example,
if only one marked field occurs and $R=\prod_i S_i^{a_i}$, it is
enough that $\sum_{i:K\subset D_i} a_i/d_i<1/2$.

\subsection{Exact tests for powers with CM elliptic factors}\label{mix:power}
Fix a projective K3 surface $S$ and abbreviate $T,D,d$ as above.
Assume $D$ contains an imaginary quadratic field. It is CM by
the classification of transcendental endomorphism fields
\cite[\S2]{VarP}. The adjoint involution on $D$ is conjugation.
Indeed the cup product pairs the two period lines nondegenerately,
so the adjoint embedding is conjugate to the period embedding.

For $K,L\subset D$ imaginary quadratic, allowing $K=L$, set
\[
 B=KL,\qquad h=d/[B:\Q],\qquad
 M_B=\bigwedge\nolimits_B^h T\ \subset\ T^{\otimes h}.
\]
Here $M_B$ denotes the descended sum of the top alternating
lines of the $B$-eigenspaces, as in Corollary~\ref{ell:powers}.
In $V_{F_K}\otimes V_{F_L}$ let $N_{KL}$ be the full product
when $K\ne L$, and the sum of the two equal-sign lines if $K=L$.
This subspace is rational, with algebraic projector by the CM
endomorphisms. The test $\mathcal D(K,L)$ asks for a nonzero
algebraic Hodge map
\begin{equation}\label{mix:test}
              M_B(h-1)\longrightarrow N_{KL}
\end{equation}
extended by zero on the complementary summands of $T^{\otimes h}$.
Equivalently one asks for a class in codimension $h+1$ on
$S^h\times F_K\times F_L$ representing such a map by duality.
The projector onto $M_B$ is algebraic. Each embedding projector
is a linear combination of $D$-actions, algebraic by
$\HC(S^2)$ from \cite[Corollary~2.3]{VarP}. Tensor these,
alternate and descend the sum. This argument also supplies the
complement used in \eqref{mix:test}.

There is always a rational Hodge isomorphism in \eqref{mix:test}.
Both sides have one line per embedding of $B$, with exactly one
of type $(2,0)$ at the period embedding, its conjugate of type
$(0,2)$, and all remaining lines of type $(1,1)$. On the right
choose the actions of the quadratic fields via their holomorphic
embeddings. For different fields $K\otimes_\Q L=B$. For equal
fields use the first action. Any $B$-linear isomorphism works.
The lines are distinct as characters by Lemma~\ref{ell:singleCM}
and the independence of the two quadratic signs. Hence any
nonzero rational Hodge map is an isomorphism by transitivity.

\begin{thm}\label{mix:exact}
Let $m\ge0$ and $C$ be any product of CM elliptic curves. Retain
only the fields that embed in $D$, with multiplicities.
\begin{enumerate}[leftmargin=*]
\item With no retained field one has $\HC(S^m\times C)$. With
one distinct field $K$ the same holds if its multiplicity is one
or $m<d/2$. Otherwise $\HC(S^m\times C)$ is equivalent to
$\mathcal D(K,K)$.
\item With at least two distinct retained fields the assertion
holds if $m<d/4$. Otherwise it is equivalent to
$\mathcal D(K,L)$ on the edges of any spanning tree of the
distinct fields.
\end{enumerate}
The same tests work for $\TC_\ell$ over number fields.
\end{thm}
\begin{proof}\label{proof:loc19}
Discard absent fields by Proposition~\ref{ell:fields}. Necessity
follows by restriction to the indicated subproduct and the
existence of the Hodge maps just proved. For sufficiency contract
opposite elliptic pairs as before. In the first range the
inequality $|m_K|\le4m/d$ and parity force every entry to vanish.
For several fields and $m<d/4$ all entries likewise vanish.
Only $\HC(S^m)$ remains, known in the CM endomorphism case.

In the other ranges the test for an edge supplies algebraic
representatives for all its signed characters
$\pm x_K\pm x_L$, or $\pm2x_K$ for a repeated field.
More precisely, after extending coefficients to a splitting
field, project the class of \eqref{mix:test} onto each indicated
elliptic line. It is nonzero there since the map is invertible.
The available signed vectors generate the even-sum lattice.
For a tree take differences along paths to the root, and the
sum and difference on an incident edge give twice the root.
Indeed, with root $o$ and coordinate vectors $e_i$, every vector
$u$ with even coordinate sum has the expression
\[
 u=\sum_{i\ne o}u_i(e_i-e_o)
       +\frac{\sum_i u_i}{2}(2e_o).
\]
Conversely each signed generator has even sum. If there is only
one field the lattice is $2\Z e_o$.

To verify that generation suffices, write an arbitrary allowed
vector as a sum of signed generators. Take their external
product and contract opposite elliptic pairs. The result is
nonzero, as all elliptic spaces in this calculation are lines
and the pairings are perfect. It gives an algebraic invariant
$b\otimes u$ with $b\in T^{\otimes a}$ for some $a$, and $u$
a generator of the required elliptic tensor line. Likewise the
opposite line has an algebraic invariant $b'\otimes u'$ with
$\langle u,u'\rangle=1$. Given any invariant $v\otimes u$
in the required degree, $b'\otimes v$ is invariant on a power
of $S$, by contraction. Thus it is algebraic by
\cite[Corollary~2.3]{VarP}. A dual invariant to $b'\otimes u'$
pairing nontrivially with it can be chosen among algebraic
tensors by taking the complex conjugate with respect to the
rational structure and using the polarizations. These are
positive definite in the resulting Hodge type after a Tate
twist. Its elliptic line is spanned by $u$. Contract its K3
slots with $b'$ in $b'\otimes v$ and divide by the nonzero
scalar. This produces $v\otimes u$ algebraically. All extra
powers occur only in intermediate correspondences. Scalar
descent and Section~\ref{sec:main} give the result.
\end{proof}

\subsection{Obtaining the tests from the Clifford action}\label{mix:spin}
The preceding tests involve a specific alternating class. We
give a construction when the Kuga--Satake map is known. We use
the full even Clifford realization $H=H^1(A_S,\Q)=C^+(T,q)$ and
the tensor
\[
 \mu:T(1)\to\End(H),\qquad t\mapsto (a\mapsto t a w),
 \qquad q(w)\ne0 ,
\]
with $w$ rational, as in \cite[\S3.2 and Remark~3.4]{FloK}.
The assertion that $\mu$ is algebraic uses a polarization to
identify $H^\vee$ with $H(1)$. A different nonisotropic $w$
changes the tensor by an invertible right multiplication by an
even Clifford element, a Hodge endomorphism and hence algebraic
on $H$.

\begin{prop}\label{mix:cliff}
If $\mu$ is algebraic then all tests $\mathcal D(K,L)$ hold.
In particular the products of Theorem~\ref{mix:exact} satisfy
both rational cycle assertions in this case.
\end{prop}
\begin{proof}\label{proof:loc20}
Work first over $\C$. Write $T_\C=U\oplus U^\vee$ using the two
$K$-embeddings, with the period line in $U$. Both spaces are
isotropic by the adjoint involution, and the form pairs them
perfectly. For different fields decompose $U=U_1\oplus U_2$ by
the $L$-embeddings, with $H^{2,0}$ in $U_1$. For equal fields
put $U_1=U$. Thus $\dim U_1=h$.

Here are details of the spin representation needed for this
construction. On $W=\bigwedge^*U$ the vectors in $U$ act by
exterior multiplication, the dual vectors by contraction scaled
to give the Clifford anticommutator $2q(u,v)$. The resulting
map $C(T_\C)\to\End(W)$ is an isomorphism. Indeed the products
of creation and annihilation operators give projections onto
the individual exterior basis vectors, by recording presence
or absence of each index. Applying further operators gives all
matrix units, and the dimensions agree. The even part is
therefore the endomorphisms preserving parity. In this
description $H_\C$ contains each parity of $W$ with multiplicity
$2^{\dim U-1}$ for the left action.

The connected Hodge group of $H$ acts through the spin cover of
the group on $T$, by \cite[Remark~3.2]{FloK}. The spin norm
is trivial there since it is a rational character trivial on
the circle. On $U$ the image preserves each $U_i$ because it
commutes with $B$. For $A\in\mathfrak{gl}(U)$ the infinitesimal
lift on $W$ is
\[
                  \bigwedge\nolimits_* A-\tfrac12\operatorname{tr}(A)I ,
\]
where the first term is the induced derivation. Its commutators
with creation and contraction give $A$ and $-A^t$ respectively.
This determines the lift up to a scalar since the operators
generate the full matrix algebra. The trace is zero for the
spin action, as $\mathfrak{so}(T_\C)$ is semisimple for $d\ge4$,
and the trace of the derivation is $2^{\dim U-1}\operatorname{tr}A$.
For $d=2$ the same formula follows from the half commutator
of creation and normalized contraction, acting by $-1/2,1/2$.

Consequently the vacuum line and the line $\bigwedge^h U_1$,
inside each respective copy, are stable. Write $\delta_i$
for the determinant character on $U_i$. Their characters in
rational character space are
\[
        -\tfrac12\sum_i\delta_i,\qquad
        \delta_1-\tfrac12\sum_i\delta_i.
\]
Work in the joint group with the elliptic factors. From the
Hodge isomorphism \eqref{mix:test}, the characters for distinct
fields are $\delta_1=x_K+x_L$ and $\delta_2=x_K-x_L$, so the
two displayed weights are $-x_K$ and $x_L$. For equal fields
$\delta_1=2x_K$ gives $-x_K$ and $x_K$. Character equality
after rationalization suffices by connectedness. Each indicated
line can thus be selected by algebraic maps to and from the
corresponding elliptic first cohomology, with complex coefficients.
Indeed the intertwining space commutes with extension of scalars,
and rational Hodge maps on first cohomologies are induced by
homomorphisms up to isogeny.

Now compose $h$ copies of $\mu$ in the order giving
\[
         a\longmapsto t_1\cdots t_h\,a\,w^h.
\]
Composition is algebraic by polarization contractions. Restrict
the input to the vacuum and the output to the top line of $U_1$.
For $t_i$ a basis of $U_1$ the left action is the nonzero
exterior product. More explicitly choose $a$ a rank-one matrix
with image the vacuum and functional supported on the even
part of $W$. The right multiplication precomposes that functional
with an invertible operator of parity $h$ modulo two. Some
output copy therefore gives a nonzero coefficient also for odd
$h$. Select this coefficient and precompose with the projector
onto $M_B$. The result is still nonzero by alternation. Under
$V_{F_K}^\vee=V_{F_K}(1)$ this is precisely a component of
\eqref{mix:test}. For $K=L$ the two output signs after dualizing
agree. Projection to $N_{KL}$ thus preserves the component.
All these operations give complex linear combinations of
algebraic cycles. The two endpoint projectors are rational and
algebraic, so at least one projected rational cycle has nonzero
map. This proves the assertion.
\end{proof}

\begin{cor}\label{mix:low}
If $d=2$, or $d=4$ and $D$ contains two distinct imaginary
quadratic fields, then $T$ is an algebraic retract of a tensor
product of two CM elliptic first cohomologies. If $d=4$ and
$D$ is imaginary quadratic, $T$ is an algebraic retract of
$H^1(A_S)^{\otimes2}$ with $A_S$ isogenous to a product of CM
elliptic curves and an abelian variety of dimension two having
no simple CM surface factor.
\end{cor}
\begin{proof}\label{proof:loc21}
In these ranks $\mu$ is algebraic by the argument at the start
of Section~\ref{sec:cmell}. In rank two the period field is
imaginary quadratic. Indeed a positive binary rational form has
a rational skew-adjoint generator squaring to minus its determinant
in a diagonal basis, preserving both isotropic period lines.
In the first two cases $h=1$ and Proposition~\ref{mix:cliff}
gives the retraction by taking the polarized adjoint and inverting
its composite as in Lemma~\ref{ell:singleCM}.

In the last case $\dim U=2$. The even spin part consists of
the vacuum and top lines, each repeated twice, so $H$ contains
two copies of $V_{F_K}$ over $\Q$ by the intertwining argument
above. This leaves an abelian surface up to isogeny. It cannot
be simple CM, since then $H$ and hence $T$ would have commutative
Hodge group, whereas the embedding components of $T$ are
irreducible of dimension two. The retraction is again that of
Lemma~\ref{ell:singleCM}.
\end{proof}

\subsection{Four arbitrary K3 positions}\label{mix:four}
For the first case beyond Corollary~\ref{ell:three} a single
mixed determinant remains. In the next statement an isomorphism
means an isomorphism of rational Hodge structures, without a
condition on the quadratic forms.

\begin{thm}\label{mix:fourthm}
Let $Y$ have at most four K3 positions in Theorem~\ref{ell:graph}.
The equivalence with $\HC(Y)$ holds except possibly in the
following configuration.
\begin{enumerate}[leftmargin=*]
\item There are exactly two marks, in different components,
with distinct fields $K,L$, and two unused surfaces $S,S'$.
\item $T(S)\simeq T(S')$, both have rank eight, and $D$ for
$S$ contains $KL$.
\end{enumerate}
In this configuration the assertion for $A\times P\times Y$ is
equivalent to
\[
             \HC(Y)\quad\text{and}\quad\mathcal D(K,L)
                      \text{ for } S .
\]
The same conclusions hold with $\TC_\ell$ in place of $\HC$
on the original varieties, retaining the Betti cycle test.
For the pencil, apply the graph of Corollary~\ref{ell:pencil}.
The same conditions suffice under its respective hypotheses.
\end{thm}
\begin{proof}\label{proof:loc22}
Assume $\HC(Y)$. We may suppose two components carry marks
and at least two positions remain, by Theorem~\ref{ell:graph}
and Corollary~\ref{ell:three}. This exhausts the four positions.
Write $R=S\times S'$, so $\HC(R)$ holds. By the graph theorem
we have to treat $R\times F_K\times F_L$. The case of one
transcendental position follows from Lemma~\ref{ell:singleCM},
and opposite signs of the same field contract. If either
surface is in the first case of Corollary~\ref{mix:low},
use that retraction and Lemma~\ref{ell:singleCM} on the other
surface. Henceforth both transcendental positions occur, and
the elliptic vector has one entry of absolute value two or two
entries of absolute value one.

For a contributing field in \eqref{mix:boundeq}, a rank below
six can now only contribute $1$ in absolute value, in rank
four with imaginary quadratic endomorphism field. Indeed
containment forces even rank. If the two marks have the same
field, both ranks must therefore be four. If the two fields are
different and a rank-four term contributes, the other surface
cannot contribute to that field, since adding or subtracting
a positive number at most one from one cannot have absolute
value one. It must supply the other field alone, again in rank
four. In both cases Corollary~\ref{mix:low} replaces the two
surfaces by abelian factors of dimension at most two with all CM
factors elliptic. The divisor calculation in the proof of
Corollary~\ref{intro:cm} applies without its CM or fourfold
hypothesis.

Otherwise both contributions to each of two distinct fields
must be nonzero. Both $D$ and $D'$ contain $B=KL$, so the
ranks are multiples of four and at least eight. The equality
$4/d+4/d'=1$ forces $d=d'=8$. Each embedding component has
dimension one or two. An invariant pairing up to the elliptic
character identifies the two irreducible components as twisted
duals. Thus their dimensions agree. We show that the original
rational Hodge structures are isomorphic.

For dimension two the endomorphism fields are both $B$.
The signs of the two summands in \eqref{mix:boundeq} coincide
for each field. Hence the embeddings agree on $B$ and the
central characters of the two components coincide by
\eqref{mix:matrix} and the spanning property of $\nu$. Their
derived representations are dual and therefore isomorphic, as
a two-dimensional representation of a semisimple group has
trivial determinant. They are isomorphic for the full connected
group. A nonzero rational intertwiner exists by scalar extension
of the intertwining equations, and is an isomorphism by simplicity.

For dimension one identify $D,D'$ via their period embeddings
as subfields of $L_0$, a common normal closure including $B$.
Use \eqref{mix:matrix} with this field enlarged if necessary.
Set $H_B=\operatorname{Gal}(L_0/B)$. The restrictions of the
chosen embeddings to $B$ agree by the signs. On the coset of
$H_B$ corresponding to that restriction the elliptic term is
$-2$ and no conjugate-period term occurs. The two positive
indicator sets therefore partition this coset. Each is a coset
of an index-two subgroup of $H_B$, respectively the stabilizer
of $D$ and of $D'$. Distinct index-two subgroups have intersecting
cosets, since the map to their two sign quotients is surjective.
Consequently the subgroups agree and $D=D'$ in period coordinates.
Both structures are lines over this field with the period and
conjugate-period types at the same embeddings. A field-linear
isomorphism respects all Hodge types, as required.

Finally $\HC(R)$ makes such an isomorphism and its inverse
algebraic, by projecting the corresponding classes on $R$.
Thus we can replace $S'$ by $S$ on the transcendental summand
in either direction. Theorem~\ref{mix:exact} for $m=2$ now gives
precisely the displayed equivalence. Necessity of $\HC(Y)$
follows by restriction. The arithmetic and pencil statements
follow as in Proposition~\ref{mix:budget}. For the pencil we
do not deduce necessity of a test by formally adding elliptic
classes to the roots.
\end{proof}

\begin{example}\label{mix:example}
Given a rank-eight $S$ as in Theorem~\ref{mix:fourthm}, take
two nonisogenous non-CM elliptic curves $E,E'$ and put
\[
 P=E\times E',\qquad
 Y=S^2\times\Km(E\times F_K)\times\Km(E'\times F_L).
\]
The two Kummer transcendental spaces are the indicated mixed
elliptic tensors by the resolution and quotient correspondences
of Lemma~\ref{lem:isom}. Neither non-CM ideal occurs on $T(S)$
by Lemma~\ref{ell:types} and its rank. In $Y$ alone either
mixed tensor would have a single slot for its independent
$\mathfrak{sl}_2$, so $\HC(Y)$ follows from $\HC(S^2)$.
On adjoining $P$, the assertion is exactly the algebraicity of
the codimension-three test on $S^2\times F_K\times F_L$.
This explains why the example isolates a cycle question even
when the fixed product is understood. It gives no
counterexample to algebraicity.
\end{example}

The result for the rank-eight case requires no conjecture when
the precise tensor of Proposition~\ref{mix:cliff} is known to
be algebraic. A proposed additional source for that tensor is
the quadratic-locus statement of \cite[main theorem]{QuadKS},
under its rational isometric embedding condition
$T\hookrightarrow U_\Q^2\perp\langle-1\rangle^4$. We record
this only as a conditional application. The rank and endomorphism
field conditions above do not supply that embedding in our
argument. The withdrawn general assertion \cite{WithdrawK}
is not used. For comparison, the reduction in
\cite[Theorems~A--C]{Osp} addresses systems of all powers of
mixed K3 surfaces. The fixed-position criterion here keeps the
available CM elliptic slots and distinguishes the two degrees
$d/4$ and $d/2$.

\subsection{Different surfaces with unrestricted multiplicities}
The same contraction argument gives a bound on the number of
additional cycle tests even if several unrelated transcendental
structures enter. Here the premise concerns all powers of their
product. For a variety $Z$ write $\HC^\infty(Z)$ for
$\HC(Z^n)$ at every $n\ge1$.

\begin{thm}\label{mix:parity}
Let $R=\prod_j S_j$ and $C$ be as in Section~\ref{mix:central}.
Retain the $k$ distinct elliptic fields contained in some $D_j$.
For $k=0$ one has $\HC^\infty(R\times C)\iff\HC^\infty(R)$.
For $k>0$ the assertion $\HC^\infty(R\times C)$ is equivalent
to $\HC^\infty(R)$ and at most $2k-1$ additional cycle tests,
specified below. Each test requires one nonzero projected
class. The same equivalence holds over number fields for the
Tate assertions on all powers with the same Betti tests.
\end{thm}
\begin{proof}\label{proof:loc23}
Discard absent fields as before. Use one curve per remaining
field and put $V=\bigoplus_j T_j$. In the joint Hodge group $G$
of $V$ and these curves write $N$ for the kernel of projection
to $\Hg(V)$. In split coordinates $N$ embeds in the elliptic
torus $\mathbb G_m^k$. For each field choose one $j$ with
$K\subset D_j$. The Hodge isomorphism \eqref{mix:test} for
$(K,K)$ shows that $2x_K$ is trivial on $N$. Thus $N$ is a
subgroup of $\{\pm1\}^k$. Take the following tests.
\begin{enumerate}[leftmargin=*]
\item For each $K$ use $\mathcal D(K,K)$ on the chosen surface.
\item Take a basis of the annihilator of $N$ in $(\F_2)^k$.
For each basis vector take its lift $m$ with entries zero or one.
In $V^{\otimes a}\otimes\bigotimes_{m_K=1} V_{F_K}$ use the
least $a\ge0$ for which some invariant has nonzero component on
the elliptic line of character $\sum m_K x_K$. Require a rational
algebraic class with nonzero such component, allowing the direct
sum of products corresponding to the words in $V^{\otimes a}$.
\end{enumerate}
To see why only binary data remain, write
$\Lambda=\{u\in\Z^k:\prod_i\epsilon_i^{u_i}=1
\ \text{for all }\epsilon\in N(\C)\}$. Identify
$\epsilon_i=(-1)^{v_i}$ and let $\overline N\subset\F_2^k$
be the resulting subspace. Then
\[
 \Lambda/2\Z^k=\overline N^\perp,\qquad
 \dim_{\F_2}\overline N^\perp=k-\dim_{\F_2}\overline N .
\]
Indeed the defining condition is $u\cdot v=0$ modulo two.
The value of the Hodge circle at $-1$ gives the all-minus
element of $N$, so the basis has size at most $k-1$.
To see existence of the indicated $a$, the inverse character
descends to $\Hg(V)_\C$ because it kills the kernel. It is a
regular function on this affine group. The representation on
$V$ is faithful and orthogonal, so inverse matrix entries are
linear in matrix entries. Hence the coordinate ring is spanned
by matrix coefficients of nonnegative tensor powers of $V$.
Under right translations the character line therefore occurs in
a finite sum of these powers, by complete reducibility. This
gives the required component and some rational invariant has
nonzero projection by scalar extension. Given defining equations
of the joint group the procedure terminates by testing the
$2^k$ signs and then successive invariant spaces by linear
equations. The bound counts cycle tests, without a uniform bound
here on $a$.

Necessity follows by taking sufficiently many copies and the
algebraic projectors. For sufficiency every character vector
occurring in an invariant kills $N$. Its integral vector belongs
to the lattice generated by the chosen binary lifts and the
$2x_K$. Their negatives are supplied by conjugation. Select one
nonzero K3 word of each tested projection. The products,
elliptic contractions and final pairing of the proof of
Theorem~\ref{mix:exact} work verbatim because every resulting
word on the K3 side occurs on a power of $R$, where the cycle
assertion is assumed. This proves the equivalence. Comparison
applies on every power separately.
\end{proof}

\subsection{Independent integer parameters without a period hypothesis}
The assertions for \emph{every} admissible rational tuple above use two different arithmetic inputs. Here is a specialization variant of the Hodge conclusion with a different hypothesis and with several independently varying parameters. The auxiliary abelian surfaces are still allowed to coincide.

\begin{cor}\label{ell:box}
Assume the integral specialization result of \cite[Theorem~6.6]{BBU}. Fix $r\ge1$. Outside $o(B^r)$ tuples of positive integers $(t_1,\ldots,t_r)\in[1,B]^r$, the Hodge conclusions of Theorems~\ref{intro:ell} and~\ref{intro:four} hold simultaneously for all multiplicities and all indicated auxiliary varieties without either the rational-label arithmetic monodromy input or the period implication. In particular a single K3 surface and arbitrary elliptic factors are allowed together with arbitrary powers of the original and mirror quintics at these labels.
\end{cor}
\begin{proof}\label{proof:loc24}
Remove the coordinates $1$ and repeated labels at a cost $O_r(B^{r-1})$. By \cite[Corollary~8.7]{Katz} the invariant variation of the original family has geometric group $\Sp_4$. Its comparison with the mirror is given by Lemma~\ref{orig:mirror}. Fix an integer $h\ge3$ and consider the two variations at $t$ and $t+h$ on the common open. The finite singular sets of the original families are disjoint. Loops around the first set generate its monodromy while acting trivially on the second, since the affine line minus the first set is generated on fundamental groups by small based loops around those punctures. Interchanging the sets gives the product group. The fixed part theorem \cite{Andre} then gives full generic Hodge group for both invariant spaces together. Apply \cite[Theorem~6.6]{BBU} to the two middle variations, realized by the fibre product of the two smooth families by K\"unneth, and project to the invariant summands. One can also use the invariant subvariations with the induced integral lattices as in \cite[Definition~6.3]{BBU}. Thus for each fixed $h\ge3$ the number of exceptional pairs at distance $h$ in $[1,B]$ is $o(B)$. For individual factors the same theorem gives $o(B)$ exceptions.

Classify the remaining labels by the rational Hodge isomorphism class of $\mathfrak{sp}(V_t)$ with circle acting by conjugation. Equal classes are impossible in an independent pair. For any fixed $M>3$, partition $[1,B]$ into blocks of length at most $M$. In each block an occurrence of a given class is within two positions of its first occurrence or gives an exceptional pair at one of the distances $3,\ldots,M-1$. The maximum class size is therefore at most $3\lceil B/M\rceil+o_M(B)$. Taking the upper limit after division by $B$, then letting $M$ grow, gives $o(B)$ uniformly over the classes. Summing the squares of their sizes gives $o(B^2)$, since their sum is at most $B$. A union bound over coordinate pairs now applies.

In a subdirect Hodge group each simple symplectic Lie algebra is the image of a unique simple ideal, as in the proof of Theorem~\ref{intro:overlap}. Two projections using the same ideal would identify the adjoint Hodge structures, which was excluded. The joint group is therefore the product. The torus-rank argument of Theorem~\ref{thm:actual} uses only rationality of the labels and their admissibility. Its remaining Hodge proof and the graph argument apply with this product directly. The symplectic ideals are independent of the K3 and abelian cohomologies by the same adjoint exponent argument as in Corollary~\ref{cor:dwork}, uniformly in these auxiliaries.
\end{proof}

\subsection{How many elliptic classes does the pencil contribute?}

For $t\in I$ let $P_{v,t}=\operatorname{Jac}(Z_{v,t})$ as in
Proposition~\ref{prop:ret}. We use geometric isogeny classes throughout.

\begin{cor}[A single possible elliptic class]\label{ell:oneclass}
With the hypotheses of Theorem~\ref{intro:allk3}, both equivalences
there hold. One may adjoin to $X$ any product $P$ of non-CM elliptic
curves provided the following set has at most one element:
\[
 \{[E]: E\text{ a factor of }P\}
 \ \cup \begin{cases}
   \{[J]\},& m_{-1}>0,\\
   \varnothing,&m_{-1}=0 ,
 \end{cases}
 \qquad P_{4,-1}\sim J^2 ,
\]
where a missing exponent is zero. Alternatively, with no restriction
on $P$ beyond non-CM and with no individual simplicity input, both
equivalences hold if at most one K3 position has transcendental rank
four. In particular, under the respective group inputs and the K3
result of \cite[Corollary~E]{Series11}, both cycle assertions on
$X\times P\times Y$ hold if all but at most one of the K3 positions
$S$ satisfy
\[
 \dim T(S)=5\qquad\text{or}\qquad
 \bigl(\dim T(S)=6,\ \End_{\rm HS}T(S)=\Q,\ i_W(T(S))=2\bigr),
\]
where $i_W$ is the Witt index over $\Q$.
\end{cor}
\begin{proof}\label{proof:oneclass}
For $t\ne-1$ with $m_t>0$, individual simplicity gives no elliptic
factor. For $t=-1$ there is one simple surface $P_{3,-1}$ and one
square up to isogeny. These are precisely the inputs
\cite[Lemma~3.14 and Proposition~3.15]{Series03}, also presented in
\cite[Theorem~E and Proposition~12.6]{Series05}. They use the same
inertia comparison away from $-1$. We count it as a single input.
The toric-rank calculation in Theorem~\ref{thm:actual} shows that
$J$ is non-CM. Neither an isogeny among the simple surfaces nor
a repeated copy of an original creates a further elliptic class.
Mirror positions contribute none. Thus the set in the statement is
exactly the root set for $P^+$ in Corollary~\ref{ell:pencil}.
Every component of the graph contains a root since each new
vertex is joined to an old one. With zero or one root there cannot
be two marked components, whatever the number of K3 positions.
Corollary~\ref{ell:pencil} now applies. Taking $P$ empty proves
Theorem~\ref{intro:allk3}, including the case when $-1$ occurs.

For the second assertion every mark consumes a different K3
position of type $V_E\otimes V_F$ by Lemma~\ref{ell:types}. Such
a position has rank four. Thus there is at most one mark even
before the deletion in Proposition~\ref{ell:fields}. This argument
only uses the toric-rank dichotomy proved in Theorem~\ref{thm:actual}.
In the stated mixed ranks, \cite[Corollary~E]{Series11} gives the
generalized Hodge conjecture for $Y$, allowing one further K3
surface. In degree $2j$ and coniveau $j$ the supporting sources
contribute degree zero, giving precisely cycle classes, so $\HC(Y)$
holds. For number-field models the comparison and trace in
Section~\ref{sec:main}, using \cite[Theorem~10.3 and Remark~10.4]{Com},
give $\TC_\ell(Y)$ at every prime. Apply the second assertion in
the respective realization.
\end{proof}

The rank-eight determinant class in Theorem~\ref{intro:four} is
still needed as a test in the two-component configuration with
independently adjoined elliptic factors. Its algebraicity is not
established by excluding this configuration for the pencil alone.
No Fermat factor is included in Corollary~\ref{ell:oneclass}.

\begin{cor}[Auxiliary products under specialization]\label{ell:boxesplus}
Fix a number field $k\subset\C$, a finite nonempty set of primes
$\Lambda$, nonzero integral linear forms $L_i$ in $s\ge1$ variables
and nonconstant $f_i\in k(x)$, $1\le i\le r$. Suppose the functions
$T_i=f_i(L_i)$ have pairwise distinct fifth powers. Use the group
and individual endomorphism conclusions of
\cite[Corollary~7.4 and Theorem~7.5]{Series06}, including
\cite[Theorem~6.6]{BBU} for the Hodge assertion only.
Outside $o(B^s)$ tuples $\mathbf n\in[1,B]^s\cap\Z^s$ put
\[
 t_i=T_i(\mathbf n),\qquad
 X=\prod_i(D_{t_i}^{a_i}\times W_{t_i}^{b_i}),\qquad a_i,b_i\ge0 .
\]
Then for every $Y$ as in Theorem~\ref{intro:rm}, simultaneously
for all multiplicities,
\[
 \HC(X\times Y)\iff\HC(Y),\qquad
 \TC_\ell(X\times Y)\iff\TC_\ell(Y)\quad(\ell\in\Lambda),
\]
in their respective settings. For a smooth geometrically connected
curve over $k$ and nonconstant parameters $T_i$ in its function field
with distinct fifth powers, the Tate equivalence holds outside
finitely many closed points of any prescribed bounded degree,
using \cite[Theorem~G\textup{(i)} and Corollary~7.4]{Series06}.
\end{cor}
\begin{proof}\label{proof:boxesplus}
For boxes the group assertions of \cite[Theorem~7.5]{Series06}
give condition \textup{(3)} of Section~\ref{sec:dwork}. Apply its
auxiliary assertion separately to each singleton $\{i\}$.
The excluded reciprocal relations in that assertion concern two
distinct indices, so they impose no further condition. Thus each
$P_{v,t_i}$ is geometrically simple with endomorphism algebra
$\Q(\sqrt5)$. Intersecting finitely many density-one sets preserves
density one. For the curve, the two cited results give the same
arithmetic group and the same individual assertion, again by taking
singletons and now removing finitely many points of bounded degree.
The arithmetic specialization uses Cadoret--Tamagawa and the
endomorphism specialization of Orr--Skorobogatov--Zarhin
\cite[Theorems~A.1--A.2]{OSZ} as applied in \cite[\S7]{Series06}.
Pass to the common smooth open, removing poles, zero, singular
parameters and coincidences of fifth powers. These excluded values
are finite on a curve and cost $O(B^{s-1})$ in the box by the
nonzero polynomial bound after clearing denominators.

In both cases the split mirror and Appendix~\ref{sec:app} supply
\textup{(1)--(2)} of Section~\ref{sec:dwork}. The required
correspondences are defined over a finite extension, which leaves
connected monodromy unchanged. Apply Corollary~\ref{cor:dwork}.
Its normalized trace gives descent over each prescribed finite
extension even when a representative is initially defined over
a larger field. The exceptional sets concern the parameters alone.
No independence between the auxiliary surfaces is used, and
$\Lambda$ is fixed before taking the limit.
\end{proof}

\subsection{Further factors by rational retraction}
The abelian assertion of Corollary~\ref{cor:dwork} allows smooth projective curves of genus at most three, as well as Fermat hypersurfaces of arbitrary degrees and dimensions. Here the hypothesis on CM classes in Corollary~\ref{intro:cm} is retained. For a curve $C$ its two even cohomology groups have point and fundamental projectors after a finite extension. In degree one pullback along the Abel map $C\to J_C$ is an isomorphism. Its inverse is an algebraic correspondence, since by duality on $C$ it is a rational $(1,1)$ class on $C\times J_C$. For genus at most three the Jacobian has the required dimension. For a Fermat curve of degree $d\ge3$, a basis of holomorphic one-forms on the affine chart $x^d+y^d+1=0$ is
\[
     x^{a-1}y^{b-1}\,dx/y^{d-1},\qquad a,b\ge1,\quad a+b<d .
\]
These have distinct characters $(a,b)$ for the two diagonal root groups, disjoint from their conjugates. Thus the image of the rational group algebra on $H^1$ is commutative semisimple of dimension $2g(C)$, since all characters over a splitting field occur once. It acts by rational endomorphisms of the Jacobian, which is therefore CM.

For clarity, write $F_r$ for the degree-$d$ Fermat hypersurface of dimension $r$. For $r,s\ge1$ and $\epsilon^d=-1$, the rational map used in Shioda--Katsura induction \cite{SK} is
\[
   F_r\times F_s\dashrightarrow F_{r+s},\qquad
   (x,y)\longmapsto
   [x_0 y_{s+1}:\cdots:x_r y_{s+1}:
                 \epsilon x_{r+1} y_0:\cdots:\epsilon x_{r+1} y_s].
\]
The displayed $d$th powers sum to zero. The base ideal is locally $(x_{r+1},y_{s+1})$ near its smooth center $F_{r-1}\times F_{s-1}$. Its blow-up resolves the map. On the chart $x_{r+1}=y_{s+1}=1$ a general image point determines the common scale of its two blocks up to $d$ choices by setting the sum of the first block of $d$th powers equal to $-1$. Thus the resolved map has degree $d$. Pullback with pushforward divided by $d$ is a cohomological retraction. The codimension-two blow-up adds the cohomology of the center with twist $(-1)$ via the exceptional divisor and its projection. Taking $s=1$ and iterating reduces to products of Fermat curves and points. Degree one is projective space, and degree two has a rational base curve of genus zero in this induction. These retractions are algebraic over a finite extension and work in both realizations. Tensoring them and tracing after the calculation proves the assertion for mixed degrees.
\section{Examples and limits}
For a simple abelian surface $A$ with real quadratic endomorphism field, take $S=\Km A$. The hypotheses giving common action are realized by $T(S)\simeq T(A)$ via the quotient map. The mixed correspondence has nonzero component in $T(A)\otimes T(S)$ under the pairings. It cannot be written as a sum of exterior products of single-factor Hodge classes. This shows why the common action in Theorem~\ref{intro:overlap} has to be treated.

When $Y$ is a single K3 surface the Hodge assertion is the divisor theorem plus points and the fundamental class. Its Tate assertion follows by the same comparison as in Section~\ref{sec:main}. In particular Corollary~\ref{cor:dwork} then gives surjectivity on the indicated mixed products under only the family hypotheses. For a product of several K3 surfaces the independent cycle problem on $Y$ remains. No general statement for all K3 products is used. The arguments use rational projections, isogeny inverses and normalized traces. They yield no integral surjectivity assertion.

\appendix
\section{The cohomological retraction for the pencil}\label{sec:app}
The quotient computation in Lemma~\ref{orig:mirror} and the
generic orbit of lines in Section~\ref{orig:cyl} reproduce the
argument of \cite[Lemma~3.1 and \S3.2]{Series03}. We include them
to specify the field and the summand used in Section~\ref{sec:dwork}.
Theorem~3.3 of \cite{Series03} treats the individual permutation
orbits over the ground field at the curve level. Proposition~\ref{prop:ret}
below needs only the whole complement after finite extension.
The genus-two Jacobians here are the $A_{v,t}$ of
\cite[Proposition~8.1 and its proof]{Series06}, with the same
involution on \eqref{orig:models}. The integral image of one moving
family in \cite{Series01} plays no role in this argument.

We give a direct argument for the entire complementary summand.
The calculation requires no identification of individual character
orbits with a prescribed curve and no integral splitting. Set
\[
   q=\overline{\{(x,y):\prod x_i\ne0,\quad y_i=x_i^5/\prod_jx_j\}}
       \ \subset D_t\times W_t,\qquad
   e_0=\frac1{125}\sum_{h\in H}h^*.
\]
Write $U_t$ for the mirror torus hypersurface, $D_t^\circ$ for
its inverse image on the torus and $M_t=(1-e_0)H^3(D_t)$.
Over a geometric field the projector acts on rational cohomology.
Its invariance under permutation of the summands gives descent.
We will prove over finite extensions of the parameter fields
that the isomorphism in condition \textup{(2)} of
Section~\ref{sec:dwork} is induced by rational algebraic correspondences
with algebraic inverses on the indicated summands.
\noindent\emph{Conventions on cycles and groups.}
A cycle of codimension $\dim X+r$ on $X\times Y$ acts by
$z\mapsto p_{Y*}(p_X^*z\cup [\Gamma])$ from $H^i(X)(a)$ to
$H^{i+2r}(Y)(a+r)$. The graph acts by pushforward and the transpose
by pullback. Composition uses the intersection of the two pullbacks
on a triple product and projection to the outer factors. The projection
formula gives composition of the actions. We use compatibility of
cycle classes with proper pushforward, products, and refined restriction to a
smooth fibre, as in \cite[\S\S6.2, 16.1, 19.1]{Ful} and
\cite[\S\S45.3, 45.7]{Stacks}. We use smooth proper base change,
comparison with Betti cohomology \cite[Theorem~20.2 and \S21]{Et}
and the geometric Frobenius trace formula
\cite[The Trace Formula]{Stacks}. A field extension of degree $d$ gives, on geometric classes,
the sum over the $d$ embeddings under pushforward of cycles. This follows
by splitting the base change into a disjoint union. The assertion works
integrally even when division by $d$ is unavailable.

\subsection{From the group action to abelian surfaces}

\begin{lem}[The invariant summand]\label{orig:mirror}
For a field $k$ of characteristic zero and $t\in k$ with $t^5\ne1$,
the graph operations on degree three satisfy
\[
 q_*q^*=125\,\mathrm{id}_{V_t},\qquad
 q^*q_*=\sum_{h\in H}h^*=125e_0 .
\]
Thus $q^*:V_t\to H^3(D_t)^H$ and $q_*/125$ are inverse over $k$.
The two undivided identities hold on integral lattices modulo
torsion and commute with transport along the smooth pencil.
\end{lem}
\begin{proof}\label{proof:loc25}
Use the closure of the graph of the finite \'etale quotient
$\pi:D_t^\circ\to U_t$ given by $x_i\mapsto x_i^5/\prod_j x_j$ on the
coordinate torus. To compute the degree choose a fifth root of each $y_i$.
Their product is a fifth root of unity. Adjusting one root makes
the product one. The choices remaining form one orbit of the
product-one group. Passing to projective coordinates removes its
scalar subgroup. The same construction in families is \'etale
since the $y_i$ are units and five is invertible. Thus
\[
  D_t^\circ/H=U_t,\qquad \deg(\pi)=5^4/5=125 .
\]
Over $D_t^\circ$ this closure is the graph itself.
The same holds over $U_t$ by finiteness of $\pi$. Thus both operations on
the open parts, pullback and trace, are restrictions of algebraic
correspondences on the compactifications.
To justify injectivity in degree three use the weight spectral sequence
for the complement of a simple normal crossings divisor
\cite[\S3.2]{Del}. The term entering $H^3$ of the compactification at
$d_1$ is the sum of $H^1(-1)$ of its boundary components. Higher
differentials vanish by purity, so vanishing of these $H^1$ suffices.
For $D_t$ all coordinate intersections are smooth Fermat sections of
the expected dimension or empty, and weak Lefschetz applies to the
surfaces. For the mirror see also \cite[Lemma~2.1]{Monodromy}. In its smooth fan,
an orbit corresponding to a cone meets the hypersurface transversally
or does not meet it. Indeed the surviving face terms of the Laurent
equation at any nonzero cone are the coordinates $y_i$ attaining
minimal order. Their sum is zero, since the minimum is negative by
$\prod y_i=1$. After dividing by one minimal $y_j$, the ratios
$y_i/y_j$ are part of a basis of characters of the orbit. To check this,
in $\Z^5/\Z(1,\dots,1)$ at least one index lies outside the minimum
set, so omit it and use ordinary elementary basis changes. The ratios
are in the annihilator of the cone and remain a primitive independent
set there. The initial equation is thus $1+\sum z_i=0$, smooth and
rational when nonempty. This also proves the normal crossings
claim in the smooth toric charts. Each boundary surface is rational
since lower orbits meet the hypersurface in dimension at most one.
Its $H^1$ vanishes by smooth birational invariance.

Explicitly, write $X$ for either compactification, $j$ for its open
immersion, and $B^{[r]}$ for the disjoint union of the $r$-fold boundary
intersections. The source of $d_r$ into $E_r^{0,3}$ is a subquotient of
$H^{2-r}(B^{[r]})(-r)$ of weight $2+r$. Thus the relevant edge sequence is
\[
 H^1(B^{[1]})(-1)\xrightarrow{\ \sum i_*\ } H^3(X)
          \xrightarrow{j^*}H^3(X^\circ).
\]
If $u,v$ are graph pullback and pushforward, respectively, proper
base change on the restricted graphs gives
\[
 j_W^*(vu-125)=0,\qquad
 j_D^*\Big(uv-\sum_{h\in H}h^*\Big)=0.
\]
Here the second identity uses the decomposition of
$D_t^\circ\times_{U_t}D_t^\circ$ into the disjoint graphs of $h$.
The zero left term in the edge sequence makes each restriction
injective, proving the two identities on the proper spaces.

These geometric arguments apply over any characteristic-zero parameter
field by embedding a field of definition in $\C$ and comparing.
Since the undivided graph operations preserve integral cohomology,
the same identities hold on the free quotients by injectivity into
their rationalizations. Divide the trace by $125$ for the
rational inverse. The argument on the boundary matters here.
These maps also commute with transport in the smooth family. The
relative closed graph lies in $D\times_{D/H}W$ by the resolving
morphism of the toric model, hence is finite over $W$. In each fibre
the part over the boundary has dimension at most two. The refined
restriction of the graph is therefore its fibre graph with multiplicity
one, as can be checked on the torus. Its action is a morphism of local
systems by smooth proper base change.

Generic finiteness of a rational map alone would not suffice. For
instance the rational inverse to blowing up a smooth threefold along
a curve of positive genus kills the additional $H^1(-1)$ of the
blow-up under graph pullback.
\label{idx:en1}\end{proof}

\subsection{A rational cylinder from the full orbit of lines}\label{orig:cyl}

Candelas, de la Ossa, van Geemen and van Straten
\cite[\S1.5]{CdOGS} predicted the four-dimensional kernel for
a moving family of lines. Here we take an entire group orbit.
We need a curve retraction before we can apply a theorem about
homomorphisms of abelian varieties. The composition of a cylinder with
its transpose is particularly useful here. It is defined by a cycle
on two copies of the threefold and therefore has good specialization
even if the parameter curve becomes singular.

Let $\eta$ be a geometric generic point of the pencil. By the
description of the Hilbert scheme of lines in
\cite[Theorem~5.1]{Mustata}, the generic fibre has a projective
one-dimensional component. Existence over $\overline{\Q(t)}$ follows
also from the complex description since geometric dimension is
unchanged by extension of algebraically closed fields. Choose such a
reduced curve, write $b$ for its Pl\"ucker degree, and take the sum
of all its translates by
$H\rtimes\mathfrak S_5$, counting repetitions. The curves and their
normalizations descend to a finite extension of $\Q(t)$ containing
$\mu_5$. Denote by $B$ the disjoint union of the normalizations.
For the incidence $p:U\to B$, $q_U:U\to D_\eta$, put
\[
 \alpha=p_*q_U^*: H^3(D_\eta)(1)\longrightarrow H^1(B),\qquad
 \beta=(q_U)_*p^*: H^1(B)\longrightarrow H^3(D_\eta)(1).
\]
Here $p$ is the projectivization of the tautological rank-two bundle.
The incidence has dimension two in $B\times D_\eta$. Its
class has codimension two in either order of the factors. The
degree shifts of its two actions are consequently
$2(2-3)=-2$ and $2(2-1)=2$, respectively, giving the twists
in the preceding display. The cycle inducing $\beta\alpha$ is the proper image, with cycle
multiplicities, of $U\times_B U$ under the two evaluations. Indeed
flat base change for $p$ computes $p^*p_*$ by this fibre product.
The same cycle is obtained by starting with the curve cycle in the
Grassmannian and pulling it back along the twofold relative product
of the universal line. This follows from the projection formula
for the finite normalization maps.

\smallskip
\noindent\emph{The limit of the orbit.}
Use a discrete valuation above $t=0$ in the chosen extension and take
the flat closure of each curve in the Grassmannian. The closure is
flat because the local modules have no torsion over the valuation
ring. Projectivity preserves its positive Pl\"ucker degree. Every
limiting line is on $D_0$ since incidence with the hypersurface is
closed. Its five coordinates are binary linear forms whose fifth
powers sum to zero. The fifth powers of up to five distinct
projective forms are independent by the Vandermonde determinant,
after moving the point at infinity away from them. Each nonzero
proportionality class of coordinates therefore has at least two
members. The line has rank two, so there are two such classes and
one consists of a pair. Hence it joins a vertex $x_i=r x_j$ on the
$ij$ coordinate line, $r^5=-1$, to a point of
\[
 F_{ij}=\{x_i=x_j=0,\ \sum_{k\ne i,j}x_k^5=0\}.
\]
Conversely all these joins are lines on $D_0$. Each family embeds as a
plane quintic in Pl\"ucker coordinates by wedging with the vertex.
The group of translates acts transitively on the fifty curves, since
a change of the ratio $r$ can be compensated in any third coordinate.
The special one-cycle is therefore $d\sum_{i<j,r}[F_{ij,r}]$ with
$d>0$ integral. Embedded points have no effect on this equality.
The moving surface of \cite[Theorem~5.1]{Mustata} has generic
fibre polynomial $500n-1250$. We only use positivity of the
degree of a chosen component. Each of the fifty special curves
has degree five, hence the orbit counted with repetitions gives
\[
   250d=125\cdot120\,b,\qquad d=60b .
\]
Here transitivity is used for the sum of the flat closures.
Each group element acts on the Grassmannian over the valuation ring
and takes a closure to the closure of the translated curve.
No individual generic component need have an invariant limit.

Specialization commutes with the smooth pullback from the
Grassmannian and the proper pushforward by the evaluation maps
\cite[\S20.3]{Ful}. Equivalently, form the twofold incidence bundle
over the flat closures and restrict its fundamental cycle to the
special fibre. The resulting correspondence on the relative square
acts on the smooth proper local system. Its specialization computes
the action on a nearby fibre by transport, since restriction of the
cycle class commutes with the Gysin map for the fibre
\cite[Chapters~6 and~19]{Ful}. One can work on the smooth base curve
over $\C$ near the chosen place and then use comparison. Only the
threefold family needs smooth proper base change here.

\smallskip
\noindent\emph{Crossings and self-intersections.}
Fix $i,j$ and let $\alpha_r,\beta_r$ be the two maps for the family
of cones just described, identified over the same curve $F_{ij}$.
The cones have equations $x_i=r x_j$ on $D_0$. Distinct cones meet
transversely in their common base away from the vertices, since the
differential of the Fermat equation there involves only the other
coordinates. Each incidence is an isomorphism off the vertex.
Thus the fibre product is the common section mapping identically
to each base and
\begin{equation}\label{orig:cross}
                      \alpha_r\beta_s=1\qquad(r\ne s).
\end{equation}
For the self-pairing blow up the vertex, writing $\rho$ for the
blow-up and $E'$ for its exceptional divisor. In the chart $x_j=1$
the factor $(x_i^5-r^5)/(x_i-r)$ is a unit at the vertex. The
divisor $x_i=r$ thus has multiplicity five in the three remaining
local parameters. In a blow-up chart these parameters become
$z(1,a,b)$ and the strict transform $S$ has equation $1+a^5+b^5=0$.
This identifies it with the incidence resolution, with ruling
$p_r:S\to F_{ij}$ and inclusion $\iota$. Its divisor class is
$\rho^*h-5E'$ for $h$ the hyperplane class. Each ruling meets $E'$
once. Blowing up a point adds no third cohomology by excision and
$H^3(\PP^2)=0$, with the exceptional class surjecting onto
$H^2(\PP^2)$. Consequently $\rho^*\rho_*=1$ in degree three and
self-intersection \cite[\S6.2]{Ful} gives
\[
 \alpha_r\beta_r(z)=(p_r)_*\iota^*\rho^*\rho_*\iota_*p_r^*z
      =(p_r)_*\big(c_1(N_{S/\widehat D_0})p_r^*z\big)=-4z .
\]

\smallskip
\noindent\emph{The resulting projector.}
For this computation untwist both incidence maps, so the curve
terms become $H^1(F_{ij})(-1)$ and the threefold term is $H^3(D_0)$.
Write $b=(\beta_r)_r$ as a row of maps and $a=(\alpha_r)_r$
as the column of adjoint maps.
Then $ab$ is the all-ones matrix minus $5I$ on five copies of
$H^1(F_{ij})(-1)$, of rank $4\cdot12=48$. The image of $b$ is
fixed by simultaneous scaling in positions $i,j$, since scaling
preserves each ruling. To compute the dimension of the fixed space,
let $r_\lambda$ count the diagonal
entries equal to $\lambda\in\mu_5$ for an element $g$ of the full
diagonal group. Its fixed locus is a disjoint union of Fermat
sections in the coordinate eigenspaces. Such a section in $r$
coordinates has Euler characteristic $r+((-4)^r-1)/5$ by expanding
$(1+h)^r/(1+5h)$ and integrating the top term, also giving zero for
$r=0,1$. An equivariant triangulation with barycentric subdivision
identifies the Lefschetz number of $g$ with the fixed-locus Euler
characteristic. The four even classes are fixed, whence
\[
 \operatorname{tr}(g\mid H^3)=
 \frac15\sum_{\lambda\in\mu_5}4^{r_\lambda}(-1)^{5-r_\lambda}
 =\sum_{\substack{a_i\in\{1,2,3,4\}\\ \sum a_i=0\bmod 5}}
          \prod_i g_i^{a_i}.
\]
The last equality follows by averaging
$\prod_i\sum_{a=1}^4(g_i/\lambda)^a$ over $\lambda$.
Thus precisely the displayed tuples occur, once each.
The condition $a_i+a_j=0$ leaves four choices for the
pair and $4\cdot3$ choices for the remaining triple. Hence the
image fills the $48$-dimensional fixed space and $\ker b=\ker(ab)$
is the diagonal. In particular $bab=-5b$. By adjunction $ba$ kills
the orthogonal complement of the image, giving
\[
 \sum_r\beta_r\alpha_r=-5P_{ij},
\]
where $P_{ij}$ averages the simultaneous scaling. The action of the
specialized composition on the line $a$ is therefore
$-5d\,\#\{i<j:a_i+a_j=0\bmod 5\}$. For constant tuples this is zero.
If no opposite pair occurs, at most two distinct residues can occur.
For two distinct residues $u,v$ with multiplicities $m,5-m$ the sum
would be $m(u-v)\ne0\bmod5$. Thus all nonconstant tuples have a
nonzero eigenvalue. The constant ones are precisely the $H$-fixed
part by the definition of $H$.

Transport now gives the required generic retraction. On $M_\eta$ the operator
$A=(1-e_0)\beta\alpha(1-e_0)$ is invertible. In fact the polynomial
$P(X)=\prod_{j=1}^{10}(1+X/(5dj))$ satisfies $P(A)=0$ there, so
$\big((1-P(X))/X\big)(A)(1-e_0)\beta$ is the required rational
left inverse to $\alpha|_{M_\eta(1)}$.
Writing $R(X)=(1-P(X))/X$ makes the identity explicit,
\[
  R(A)(1-e_0)\beta\alpha|_{M_\eta(1)}
      =R(A)A|_{M_\eta(1)}=(1-P(A))|_{M_\eta(1)}=1 .
\]
The polynomial quotient is defined at zero as well since $P(0)=1$.
This avoids choosing an inverse on the four-dimensional kernel. All operations are compositions
and sums of algebraic correspondences. This proves exactly the
retraction used below, independently of the multiplicity $d$.

\subsection{Identifying the factors of the zeta function}

We use the auxiliary curves of Candelas, de la Ossa and
Rodriguez-Villegas \cite[\S11.1, (11.7)--(11.8)]{CdORV}.
For $s=t^5\ne0,1$ define $C_{v,t}$ to be the smooth projective curve with
function field
\begin{equation}\label{orig:models}
 y^5=f_v(x)=x^2(1-x)^v(1-x/s)^{5-v},\qquad v=3,4.
\end{equation}
The choices $3,4$ correspond respectively to $A,B$. Each cover has four
totally ramified points $0,1,s,\infty$ and genus four. Put
\[
 r_v(x)=-t^{v+2}\frac{(1-x)(1-x/s)}{x},\qquad
 \iota_v(x,y)=(s/x,r_v(x)/y),\qquad
 Z_{v,t}=C_{v,t}/\langle\iota_v\rangle .
\]
Indeed $f_v(x)f_v(s/x)=r_v(x)^5$ and $r_v(s/x)=r_v(x)$.
Over each of the two roots of $x^2=s$ the involution fixes exactly one
point, since it acts on the five sheets by inversion followed by a
translation. There are no other fixed points. Riemann--Hurwitz gives
$g(Z_{v,t})=2$. The deck generator $d:y\mapsto\zeta_5 y$ has no
invariants on $H^1$, since the base is a projective line. The operator
$d^*-(d^{-1})^*$ exchanges the two eigenspaces of $\iota_v^*$ invertibly.
The plus eigenspace is $H^1(Z_{v,t})$ by pullback and half-trace. Hence
over the field containing $\mu_5$ the genus-four Jacobian is isogenous
to the square of the genus-two Jacobian, which carries $E$ via
$d^*+(d^{-1})^*$. In these formulas the orders at $0,1,s,\infty$ are
$2,v,5-v,-7$, all prime to five, so
$2g(C_{v,t})-2=-10+4\cdot4=6$. The inversion preserves the function
field since
\[
 (1-s/x)^v(1-1/x)^{5-v}
 =-s^v x^{-5}(1-x/s)^v(1-x)^{5-v}.
\]
The plus space has rank four, and the difference operator is an
isomorphism to the minus space because its only possible zero eigenvalue
would belong to $d=1$. Pullback from the quotient and this second
map induce an isogeny since they identify the rational first cohomologies.

\begin{prop}\label{prop:ret}
For every $t\ne0$ with $t^5\ne1$ in characteristic zero, after
a finite extension the following isomorphism and its inverse are
induced by rational algebraic correspondences:
\[
    M_t(1)\simeq H^1(P_{3,t})^{\oplus20}\oplus H^1(P_{4,t})^{\oplus30},
          \qquad P_{v,t}=\operatorname{Jac}(Z_{v,t}).
\]
\end{prop}
\begin{proof}\label{proof:loc26}
Let $k$ initially be a number field containing $\mu_5$. Fix an
auxiliary coefficient prime $\ell$, and abbreviate
$J_A=H^1(Z_{3,t})$, $J_B=H^1(Z_{4,t})$. We first compare traces
on $M_t(1)$ and $J_A^{\oplus20}\oplus J_B^{\oplus30}$.
\emph{The trace identity.}
At good places of a number field containing $\mu_5$ with residue cardinality
$q$, exclude residue characteristics $5,\ell$ and reductions with
$s=0,1$ or a pole. By
Goutet \cite[Example~6.1]{Gou}, using Wan's identification of
the mirror term as stated in \cite[Theorem~4.12]{Gou}, we
obtain for the singular quotient $Y_t=D_t/H$
\[
 \#D_t(\F_q)-\#Y_t(\F_q)=
 10q\bigl(\#C_{3,t}(\F_q)-q-1\bigr)
 +15q\bigl(\#C_{4,t}(\F_q)-q-1\bigr).
\]

To match conventions in that reference, put $\psi=t$ and
$S(q)=1+q+q^2+q^3$. The three correction terms there are
\[
 N_{\rm mirror}=\#Y_t(\F_q)-S(q),\quad
 N_{A_\psi}=\#C_{3,t}^{\rm aff}(\F_q)-q,\quad
 N_{B_\psi}=\#C_{4,t}^{\rm aff}(\F_q)-q .
\]
The respective exponents of $1-x/\psi^5$ are $2$ and $1$. The quotient
in the first term includes boundary orbits. If $\rho:D_t\to Y_t$
is the finite morphism, then $R^j\rho_*\Q_\ell=0$ for $j>0$, and
the stalk of $(\rho_*\Q_\ell)^H$ consists of constant functions on
the geometric orbit, even when its stabilizer is nontrivial. This
identifies the invariant sheaf with $\Q_\ell$ by the unit map.

The affine counts in that formula gain one point at infinity on
normalization. Each finite branch point still contributes one rational
point by total ramification. For the finite quotient the sheaf identity
above, exactness of averaging over $\Q_\ell$ and Leray give
\[
 H^m(Y_{t,\overline{\F}_q},\Q_\ell)
    \simeq H^m(D_{t,\overline{\F}_q},\Q_\ell)^H
\]
compatibly with Frobenius in every degree. All even cohomology of $D_t$ is invariant.
Consequently the left side is minus the geometric Frobenius trace on
$M_t$. The parentheses on the right are minus the traces on $H^1$.
Twisting $M_t$ by one divides the trace by $q$. Thus with
$\Phi_q$ denoting geometric Frobenius,
\[
 \begin{aligned}
 \operatorname{tr}(\Phi_q\mid M_t(1))
    &=q^{-1}\bigl(\#Y_t(\F_q)-\#D_t(\F_q)\bigr)\\
    &=10\operatorname{tr}(\Phi_q\mid H^1(C_{3,t}))
       +15\operatorname{tr}(\Phi_q\mid H^1(C_{4,t}))\\
    &=20\operatorname{tr}(\Phi_q\mid J_A)
       +30\operatorname{tr}(\Phi_q\mid J_B).
 \end{aligned}
\]
The doubling uses the two signs of the deck construction over a field containing $\mu_5$. By Chebotarev density \cite[Theorem~3.23]{Cheb}, the two continuous trace functions agree on $G_k$.
For the function field case, both representations are lisse on the
open line $t(t^5-1)\ne0$ over $\Q(\mu_5)$. The curve covers are smooth
after relative normalization by the disjoint branch sections and tame
ramification, and the involution quotient is smooth in characteristic zero.
At every rational point of this open line over $\Q(\mu_5)$ the preceding
trace proof applies. It uses the group projectors and point count alone.
In any finite quotient of its arithmetic fundamental group, Hilbert
irreducibility gives a rational specialization with surjective image,
by applying it to the connected Galois cover for the quotient
\cite[Theorem~3.4.1]{SerH}. More explicitly, trivialize each
representation modulo $\ell^m$ after choosing stable lattices.
The direct sum has finite image modulo $\ell^m$ and gives a connected
finite \'etale cover of that degree. A connected specialization is
transitive on its fibre and hence realizes the whole image, by the
regular action. One specialization per $m$ suffices.
Thus equality on the specialization groups implies equality of the
continuous trace functions, by passing through finite reductions of
stable lattices. 
Over a finite extension $L$ of $\Q(\mu_5)(t)$ the generic $M_t(1)$
is a direct summand of the first cohomology of a disjoint union
of smooth projective curves by Section~\ref{orig:cyl}. After
enlarging $L$ take points on the components. Abel maps identify
their first cohomologies with those of their Jacobians
\cite[Corollary~6.3]{MilJ}. Inverse maps are algebraic by duality
and the divisor theorem on the curve times its Jacobian, or by a
normalized Poincar\'e bundle. More explicitly, the mixed component of
that bundle pairs $H^1$ of the curve with $H^1$ of its dual Picard
variety by the evaluation pairing. The principal polarization gives
the stated inverse up to the sign convention for cup product.
Over a complex embedding a divisor class so obtained can also be
spread and specialized to the algebraic closure of $L$, then
defined over a finite extension, as in Section~\ref{sec:main}.

By Faltings's theorem for finitely generated fields of characteristic
zero \cite[Theorem~2.3]{GP} both generic representations restricted
to $G_L$ are semisimple. Equality of characters implies isomorphism:
over algebraically closed coefficients the algebra spanned by the
group on the sum is semisimple by faithfulness and semisimplicity.
Taking traces on its central block idempotents recovers all
multiplicities. Descent of an invertible intertwiner follows by
the nonvanishing determinant on the linear space of intertwiners
over the infinite coefficient field.

Every such intertwiner is a $\Q_\ell$-linear combination of maps
induced by rational correspondences. Indeed precompose with the
retraction and postcompose with the inclusion as appropriate to
extend it to a map of full first cohomologies of abelian varieties.
Apply the homomorphism assertion of \cite[Theorem~2.3]{GP} to
these full groups and compose back. Choose rational coefficients
for an invertible map $u$ and likewise for a reverse map $v$,
using that rational tuples are Zariski dense over $\Q_\ell$.
Comparison with Betti cohomology shows that both determinants are
nonzero over $\Q$. The inverse of $u$ is $(vu)^{-1}v$, where
Cayley--Hamilton expresses the inverse as a rational polynomial
using the projector as identity. This gives inverse actions in
all realizations.

Take a smooth base curve with field $L$ finite over the parameter
line above $t(t^5-1)\ne0$, by normalization. The source and target
of these final correspondences are smooth proper families over that
curve. Take the closures of the generic cycles in their relative
products. The cohomology class of each closure maps to a section
of the relative cohomology local system, with fibre classes given
by refined restriction. Cup product, trace and K\"unneth operations
respect this transport, so the identities at a geometric generic
point hold on every fibre. A closed parameter has a lift over a
finite extension and a transcendental one is treated by base change
from the generic point. The component of the space of lines used in
the generic construction need not remain smooth at a given parameter.
This proves the proposition. Together with Lemma~\ref{orig:mirror}
it accounts for $4+20\cdot4+30\cdot4=204$ dimensions.
\end{proof}

\section*{Code and reproducibility}
The optional script \texttt{k3\_checks.py} enumerates ranks and
sign subgroups generated by the all-minus vector and one further sign vector. The recorded output is \texttt{k3\_checks.txt}. The enumeration
checks the finite inequalities and parity counts. Construction of
an algebraic representative of \eqref{mix:test} requires the
separate arguments or inputs specified above. The geometric transfer and the appendix require no numerical computation. The external monodromy result has its own verification procedure. The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions. The appendix includes the author's cylinder calculation to make the application self-contained. No separate novelty claim is made for that calculation here.
\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted in developing the arguments, locating references and preparing the manuscript. The cited preprints are used at the indicated statements. No independent verification of their full proofs, human review of this draft or absolute priority claim is made here.

\end{document}